\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage[a4paper]{geometry}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{linkblue}{RGB}{16,65,121}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{pdftitle={Lyapunov stability is undecidable for homogeneous polynomial vector fields in dimension four},
 pdfauthor={Haibo Lu},pdfsubject={Dynamical systems and computability}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\LS}{\mathsf{LS}}
\newcommand{\Fin}{\mathsf{FIN}}
\newcommand{\sig}{\Sigma^0_2}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}

\newcommand{\ang}[2]{\langle #1,#2\rangle}

\newcommand{\val}{\nu}
\newcommand{\eps}{\varepsilon}

\newcommand{\Sp}{\mathbb S}
\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\arabic*)},ref=\arabic*}
\title{Lyapunov stability is undecidable for homogeneous polynomial vector fields in dimension four}
\author{Haibo Lu\\ \small Shanghai Institute of Technology}
\date{December 2026}

\makeatletter
\let\supplementmaketitle\@maketitle
\makeatother

\DeclareMathOperator{\den}{den}
\DeclareMathOperator{\num}{num}
\begin{document}
\maketitle
\begin{abstract}
We prove that Lyapunov stability of the origin for homogeneous polynomial
vector fields in four variables with rational coefficients is undecidable
at every fixed odd degree $D\ge143$. The stability set is $\Sigma^0_2$-complete
under computable many-one reductions, even for $G+aH_0$ with fixed
integer fields and a nonnegative integer parameter $a$. For each $a$,
every solution exists and is bounded on $[0,\infty)$. A coordinate plane
consists of equilibria and all other trajectories converge to zero.
Doubled angles in two orthogonal planes and the ratio of squared
radii simulate a program multiplying integers by rationals.
For a unit initial vector $\omega$, let $A_a(\omega)$ be the supremum
of the solution norm over forward times. Along a computable sequence
$a^{(j)}$, the functions
$A_{a^{(j)}}$ have uniformly computable positive integer moments and
converge to one in every finite $L^p$ on the sphere. Yet
$\{j:A_{a^{(j)}}\in L^\infty\}$, the set of indices admitting one
bound for all initial directions, is $\Sigma^0_2$-complete.
\end{abstract}
\section{Introduction}

In 1976 Arnold asked whether an algorithm can decide stability of a
stationary point from the rational coefficients of a polynomial vector
field of fixed degree \cite[problem XVII, p.~59]{arnold},
\cite[\S3]{ahmadi}. See also \cite[Problem 1976-31]{problems}.
In the machine formulation reproduced in \cite[\S1]{korda},
the number of variables is fixed as well, the stationary point is
the origin and the algorithm must halt on every input. Arnold had
already shown that a family of homogeneous quintics in three variables
has a nonsemialgebraic stability region \cite[\S2.5, Theorem 1]{arnold70}.
Nonsemialgebraicity alone does not exclude an algorithm on rational inputs.

We study the question for autonomous homogeneous fields
\begin{equation}\label{eq:field}
 \dot Y=F(Y),\qquad F\in\Q[Y_1,\ldots,Y_N]^N,\qquad
 F(cY)=c^D F(Y)\quad(c\in\R),
\end{equation}
where $N,D$ are positive integers. The origin is \emph{Lyapunov stable} if for every $\eps>0$
some $\delta>0$ ensures that each solution with $|Y(0)|<\delta$ exists
for all $t\ge0$ and satisfies $|Y(t)|<\eps$ throughout that interval.

Korda \cite[Main Theorem]{korda} proved undecidability for some fixed
dimension and odd degree. He reports the bound $N=5$ in
\cite[Remark 1.2]{korda} and asks about dimensions three and four.
In dimension two the homogeneous problem is decidable
\cite[Remark 1.3]{korda}, \cite[Theorem 9.3]{liu}. We prove
undecidability in dimension four, even when every solution converges
to an equilibrium.

Write $\LS(N,D)$ for the set of rational coefficient lists in
\eqref{eq:field} for which the origin is stable. The list has one place
per component and monomial of degree $D$, with signed binary numerators
and positive binary denominators. Write $\N=\{0,1,\ldots\}$.
A set $A$ of finite inputs belongs to $\sig$ if
\[
 e\in A\quad\Longleftrightarrow\quad
 \exists i\in\N\ \forall j\in\N\ R(e,i,j)
\]
for a decidable predicate $R$. It is $\sig$-complete if, in addition,
every set $B$ in $\sig$ has a total computable many-one reduction
to $A$, a map $f$ satisfying $b\in B\iff f(b)\in A$.

\begin{theorem}\label{thm:main}
For every odd $D\ge 143$, $\LS(4,D)$ is $\sig$-complete.
For each such $D$ there are two fixed integer homogeneous fields
$G,H_0$ of degree $D$ in four variables such that $F_a=G+aH_0$
has the following properties.
\begin{enumerate}
\item For every $a\in\N$ and every initial condition, the solution exists
on $[0,\infty)$ and is bounded there. In coordinates $(x,y,u,v)$,
every point of the plane $u=v=0$ is stationary. Every solution
starting outside this plane tends to zero.
\item The set of $a\in\N$ for which the origin is Lyapunov stable is
$\sig$-complete.
\end{enumerate}
\end{theorem}

By complementation, instability is $\Pi^0_2$-complete, where
$\Pi^0_2$ consists of the complements of sets in $\sig$.
Both the halting set and its complement belong to $\sig$, and the
complement is not computably enumerable. Since computable preimages
preserve enumerability, neither stability nor instability is computably
enumerable even on this family. A positive rescaling places the family on a line
segment whose two endpoints are stable
(Corollary~\ref{cor:line}). Even with stability promised, there is
no general algorithm computing an upper bound on the maximal ratio of
the norm to its initial value (Corollary~\ref{cor:bound}).

There is also a distinction between the maximal amplification over
all directions and its averages. For a unit initial vector $\omega$,
let $A_a(\omega)$ be the supremum of the norm over all forward times.
Theorem~\ref{thm:moments} gives a computable sequence of parameters
along which $A_a$ tends to one in every finite $L^p$ on the sphere.
Every positive integer moment can be computed uniformly from the
sequence index and the order. Yet membership in $L^\infty$ is
$\sig$-complete even along this sequence.

In dimension one the signs on the two half-lines decide stability.
It follows from planar decidability and Theorem~\ref{thm:main}
that for homogeneous fields the least dimension admitting fixed-degree
undecidability is either three or four. The bound $143$ is sufficient. The least
such degree in dimension four is unknown.

\subsection{How dimension four suffices}

The trajectories in Theorem~\ref{thm:main} have the same limiting
behavior for every parameter. Instability occurs through arbitrarily
large transient amplification. By homogeneity, it is enough to study
the change in log radius along finite segments on the unit sphere
\cite[Lemma 1.5 and \S2]{korda}. Away from the two coordinate
circles in $\Sp^3$, we use the doubled angles in the two coordinate
planes and the ratio of their squared radii. These quantities are
rational in the coordinates when each angle is represented by its
sine and cosine. The two choices of sign in each plane give the
same dynamics in these variables.

To model the distinction between pointwise and uniform bounds, we
construct a partial map on pairs consisting of a label and a positive
integer. Each step multiplies the integer by a fraction chosen
according to the label and a residue, as in the arithmetic programs
of Conway \cite{conway}. A designated instruction marks a return.
On a restart the program simulates a Turing machine from the beginning
and waits for one more signal than before. Each step consumes a prime
factor, so each path terminates. The numbers of marks over all finite
paths are bounded exactly when the machine emits only finitely many
signals.

The ratio of squared radii serves as a scale $n$. In one turn of the
first angle, which we use as a clock, we rotate the other angle by
approximately $2\pi n$ at large scale. For an encoded scale its fractional part
specifies the label and residue. We move the phase toward a point
representing this pair. During the return of the phase to zero, we
keep a quantity affine in the scale nearly constant. Its coefficients
are trigonometric polynomials interpolated at the chosen points.
The resulting change of scale implements the prescribed multiplication
with an absolute error tending to zero at large scales.

Two estimates connect these operations to stability. First, along
consecutive turns that pass the tests for a sufficiently large scale
and the correct phases, rounding gives exact adjacent integer states.
A failure costs more in log radius than all the marks in the ensuing
run of successful turns can contribute. Successful turns contract
the scale, so every trajectory in these coordinates incurs losses
infinitely often. This gives convergence to zero even from states
unrelated to any program.

In the other direction, we multiply the integers of a finite computation
by a common factor preserving all residues. We then approximate the
gain in log radius by a positive constant times the number of marked
steps. Since the scales decrease geometrically, the total error tends
to zero as the factor increases, uniformly in the path length.
Unbounded mark counts thus give instability through a sequence of
initial directions.

\subsection{Related decision problems}

Korda's main reduction \cite[(1.1)]{korda} maps halting to stability.
Shevchenko, Liu and Liu \cite[Remarks 11.4--11.5]{sll} describe the
five-dimensional reduction in Korda's supplement \cite{supp}, which
maps nonhalting to stability. The Lean formalization reported in
\cite[\S1.1]{korda} concerns the Main Theorem.

Dugongue \cite[assertion~1]{events} obtains $\sig$-completeness
for some fixed dimension and odd degree, with polynomial dependence
on one integer $n$ indexing a computably enumerable set. If the set
is infinite, the note reports a solution $X$ of the auxiliary
polynomial system $\dot X=P_n(X)$ with
\[
 \sup_{T}\int_0^T b_n(X(t))\,\dd t=+\infty ,
\]
where $b_n$ is the auxiliary output. In \cite[lines~56 and~68]{events}
both copies of the simulated machine start in the same restart state
with zero budget, and the variables representing radicals start at
their exact values. The initial state $X(0)$ is fixed as $T$ ranges over
forward times in the domain of $X$. Under Korda's projective lift
\cite[(2.4)--(2.6), Proposition~2.4]{korda}, each integral is the
logarithm of the ratio of final to initial norm on the corresponding
lifted segment. In our four-dimensional affine family each trajectory
is bounded on $[0,\infty)$. Unbounded amplification requires varying
the initial direction.

Shevchenko, Liu and Liu \cite[Theorems 1.1 and 2.4, Corollary 2.2]{sll}
prove completeness for the computably enumerable sets for homogeneous
global asymptotic stability in high dimension, and show how to lower
the degree to three for both stability problems by increasing the
dimension. Theorem~\ref{thm:main} concerns Lyapunov stability alone.
Local asymptotic stability requires in addition convergence to zero from
a neighborhood, and global asymptotic stability requires it everywhere.
For homogeneous fields, scaling gives the global property from the local
one. Our fields have nonzero equilibria arbitrarily close to zero,
so none is locally asymptotically stable.

Liu \cite[Theorem 9.3]{liu} gives complexity bounds for the planar
homogeneous problem, including the case of variable degree.
In particular, at fixed degree the planar test belongs to
DLOGTIME-uniform $\mathsf{TC}^0$. For planar polynomial fields over
$\Q$ of arbitrary degree, Liu \cite[Theorem 7.1]{curves} also proves
decidability of Lyapunov stability when the origin is a nonisolated
equilibrium. In Theorem~\ref{thm:main} the equilibrium set is exactly
the plane $u=v=0$, so the same hypothesis in dimension four still
permits $\sig$-completeness.

\paragraph{Organization.}
Section~\ref{sec:growth} relates stability to accumulated radial growth
and gives the upper bound in the arithmetical hierarchy.
Section~\ref{sec:arithmetic} constructs the integer dynamics, with
the compilation of programs in Appendix~\ref{sec:interpreter}.
Section~\ref{sec:turns} implements one step using a clock, a phase and
a scale. Section~\ref{sec:estimates} compares arbitrary trajectory
segments with finite computations. The polynomial realization in
Section~\ref{sec:realization} completes the reduction.
Section~\ref{sec:amplification} bounds amplification away from the
equilibrium plane and proves Theorem~\ref{thm:moments}.

\paragraph{Conventions and notation.}
We take angles in $\T=\R/(2\pi\Z)$ and measure them in radians.
A solution segment is a solution on a compact interval in its domain.
All stability statements are forward in time.
We use the Euclidean norm and shortest arc distance on $\T$.

\section{Radial growth on finite segments}\label{sec:growth}

The bound in Theorem~\ref{thm:main}(1) may depend on the initial
direction. Stability requires a uniform bound on amplification. We use the angular criterion in
\cite[Lemma 1.5 and \S2]{korda} and record the precise bound for
a single direction. The latter will give forward
completeness even when the stability test fails.

In any dimension put $\lambda(u)=\ang{u}{F(u)}$ and $X(u)=F(u)-\lambda(u)u$
on the unit sphere $\Sp^{N-1}$. The field $X$ is tangent to the
sphere, so its flow $\Phi$ is complete by compactness. We write
$g(s,u)=\int_0^s\lambda(\Phi_vu)\,\dd v$.

\begin{lemma}\label{lem:polar}
For $r_0>0$ and $u\in\Sp^{N-1}$ the supremum of the ratio $|Y(t)|/r_0$ over
all forward segments starting at $r_0u$ equals
$\exp(\sup_{s\ge0}g(s,u))$. A finite supremum implies forward completeness
from $r_0u$. Lyapunov stability is equivalent to
$\sup_{u\in\Sp^{N-1},\,s\ge0}g(s,u)<\infty$.
\end{lemma}
\begin{proof}
By uniqueness a nonzero solution cannot reach zero in finite time. In
polar coordinates $Y=ru$ the equations are
$\dot r=r^D\lambda(u)$ and $\dot u=r^{D-1}X(u)$. For initial direction $u_0$
and radius $r_0$ the solution has the parametrization
\begin{equation}\label{eq:polar}
 u(s)=\Phi_s u_0,\qquad r(s)=r_0\exp g(s,u_0),\qquad
 t(s)=\int_0^s r(v)^{1-D}\,\dd v.
\end{equation}
Each finite $s$ gives a finite $t$, and each compact solution segment
gives a finite angular time. A finite upper bound for $r$ ensures
$t(s)\to\infty$. A uniform ratio bound $C$ gives stability with
$\delta=\eps/C$. Conversely, take $\delta$ for $\eps=1$ in the
stability condition and use $r_0=\delta/2$ in \eqref{eq:polar}.
Every ratio is at most $2/\delta$.
\end{proof}

The quantifier over all finite times yields an upper bound in the
arithmetical hierarchy \cite[Upper bound and compact realization]{events}.
It is useful to have the underlying approximation uniform in $N,D$.

\begin{prop}\label{prop:upper}
For integer $T\ge1$, $M(T)=\max_{u\in\Sp^{N-1},\,0\le s\le T}g(s,u)$ is computable
uniformly from $T$ and the data in \eqref{eq:field}. The stability set
is in $\sig$ even with the dimension and degree included in the input.
\end{prop}
\begin{proof}
Adjoin the variable $g$ with derivative $\lambda$ to $u'=X(u)$.
On $|u|\le2$ one obtains rational bounds for the speed and the Lipschitz
constant by summing absolute coefficients with powers of two. Call the
bounds $B,L\ge1$. The right hand side is independent of the adjoined
variable. For a step $h$ the exact orbit has Euler remainder at most
$LBh^2/2$. The error at the next step is at most $(1+Lh)$ times
the previous error plus this remainder. Choosing the resulting bound
$Bh(\exp(LT)-1)/2$ below $1/2$ ensures inductively that the approximations
stay in the stated domain. We may use $3^{\lceil LT\rceil}$ in place of
$\exp(LT)$. Normalizing the nonzero points of a rational mesh of the surrounding
cube gives an algebraic mesh on the sphere. If a mesh point has
distance $\eta<1$ to a unit vector, its normalization lies within
$2\eta$ of that vector by the triangle inequality.
The initial mesh error is amplified by at most $\exp(LT)$ and the time mesh
costs at most $Bh$. Thus the finite maximum can be approximated to any
specified accuracy. If a rational approximation $m_T$ has error at most $1$, the predicate
$\exists k\in\N\ \forall T\ge1\ m_T\le k$ is equivalent to stability.
\end{proof}

\section{Finite paths with an undecidable uniform bound}\label{sec:arithmetic}

The distinction in Lemma~\ref{lem:polar} has a discrete counterpart.
We construct a partial map with a finite set of labels and one positive
integer. Each path terminates, and some of its vertices are marked.
The number of marks on paths of arbitrary length will encode a
computability problem. The control table will also determine the
degree of the polynomial field.

\subsection{Signals and returns}\label{sec:signals}

Let $\mathfrak m$ be a deterministic Turing machine started on a blank tape
with an instruction to emit a signal. Write $N_{\mathfrak m}\in\N\cup\{\infty\}$
for its number of signals, counting no emissions after it halts. Then
\begin{equation}\label{eq:fin}
 \Fin=\{\mathfrak m:N_{\mathfrak m}<\infty\}
\end{equation}
is $\sig$-complete. We recall the argument in \cite[Counting events]{events}
in terms of signals. Membership means that some bound holds
at every finite step. Conversely, given a decidable predicate $R(e,i,j)$,
at stage $s$ take the least $i\le s$ passing all tests $R(e,i,j)$
with $j\le s$, or $s+1$ if none passes. These numbers are
nondecreasing. They are bounded exactly when $\exists i\,\forall j\,
R(e,i,j)$. A machine with $e$ written into its program can emit a
signal at each strict increase. This gives the required reduction.

We first change the task of counting signals into a sequence of
computations starting from different inputs. A program acts on two
nonnegative integer counters $X,Y$, starting at address zero.
Its code $e\in\N$ is read in binary from the low bit, with infinitely
many zeros appended. Consecutive blocks $1^b0$, numbered from zero,
are instructions with the following meanings.
\begin{center}
\begin{tabular}{cl}
\toprule
$b$ & instruction\\
\midrule
$0$ & $\mathsf P$. If $X>0$, replace $(X,Y)$ by $(X-1,Y+1)$.\\
$1$ & $\mathsf Q$. If $Y>0$, replace $(X,Y)$ by $(X+2,Y-1)$.\\
$2$ & Return the pair $(X,Y)$.\\
$3+j$ & Jump to block $j$.\\
\bottomrule
\end{tabular}
\end{center}
For $\mathsf P$ and $\mathsf Q$ a successful transfer skips one block.
On failure both counters are unchanged and control goes to the next block.
In particular a transfer followed by two jumps allows arbitrary
destinations. For example, the list $(0,2,3)$ repeatedly transfers
one unit of $X$ to $Y$, jumping back to block zero after each success.
It returns $(0,X+Y)$.

Write $\val_p(m)$ for the exponent of a prime $p$ in a positive
integer $m$. We use $\val_3(X+2Y)$ to specify which signal to wait for.

\begin{lemma}\label{lem:fin}
From $\mathfrak m$ one can compute a code $e(\mathfrak m)$ with the
following behavior for \emph{all} inputs $X,Y$. The program never returns
if $X+2Y=0$. Otherwise, with $k=\val_3(X+2Y)$, it returns exactly if
$N_{\mathfrak m}\ge k+1$. The returned pair is $(X',0)$ with
$X'>0$ and $\val_3(X')=k+1$.
\end{lemma}

The proof in Appendix~\ref{sec:interpreter} simulates the tape with
finitely many counters and stores them as odd-prime exponents in $X$.
The extra factor of two in $\mathsf Q$ allows arithmetic on these
exponents even though $X+Y$ never decreases.

\subsection{A fixed interpreter}\label{sec:fixed}

The interpreter loads an integer $E$ determined by a single parameter
$a\in\N$. We choose $a$ to give $E=e$ for any prescribed program code
$e$. Put
\begin{equation}\label{eq:parameter}
 \begin{aligned}
 M&=2\cdot3\cdot5\cdot7\cdot11=2310,\qquad B=1+36M=83\,161,\\
 q&=B+13Ma,\qquad z=(q+1)/2,\qquad E=\val_2(z).
 \end{aligned}
\end{equation}
Both $B$ and $q$ are $1$ modulo $M$ and divisible by $13$.
We have $z\equiv1\bmod (M/2)$ and $13\nmid z$.
Since the slope of $z$ in $a$ is odd, we can take $a$ to be the
least nonnegative solution of
\begin{equation}\label{eq:solve}
 z\equiv 2^e\pmod{2^{e+1}} .
\end{equation}
This gives $E=e$ by a total computable procedure, with no efficiency claim.

The interpreter has five counters $C,I,T,Y,X$, associated in that
order with the primes $2,3,5,7,11$. They hold the remaining binary
code, an address or instruction number, temporary storage, and the
two counters of the simulated program. Each label $i$ tests a single counter, of prime
$\ell_i$. A positive test decrements the tested counter by one.
A zero test leaves it zero. The table gives the destination on each
exit and any further changes. Here $+U$ adds one to $U$, and
$+2X$ adds two to $X$. The middle four rows occur
twice, first for $h=d$ to discard bits and then for $h=r$ to read them.

\begin{center}
\begin{tabular}{lc ll}
\toprule
label & test & zero & positive\\
\midrule
$\mathsf{fetch}$ & $C$ & $\mathsf{skip}$, set $C=E$ & $\mathsf{fetch}$\\
$\mathsf{skip}$ & $I$ & $r$ & $d$\\
\midrule
$h$ & $C$ & $h_0$ & $h_*$\\
$h_*$ & $C$ & $h_1$ & $h$, $+T$\\
$h_0$ & $T$ & $D_0(h)$ & $h_0$, $+C$\\
$h_1$ & $T$ & $D_1(h)$ & $h_1$, $+C$\\
\midrule
$\mathsf{op}_0$ & $I$ & $\mathsf P$ & $\mathsf{op}_1$\\
$\mathsf{op}_1$ & $I$ & $\mathsf Q$ & $\mathsf{op}_2$\\
$\mathsf{op}_2$ & $I$ & $\mathsf{fetch}$, mark & $\mathsf{fetch}$\\
$\mathsf Q$ & $Y$ & $\mathsf{skip}$ & $\mathsf{skip}$, $+I,+2X$\\
$\mathsf P$ & $X$ & $\mathsf{skip}$ & $\mathsf{skip}$, $+I,+Y$\\
\bottomrule
\end{tabular}
\end{center}
The exits for these two groups are
\[
 \begin{array}{c|cc}
 h&D_0(h)&D_1(h)\\ \hline
 d&\mathsf{skip}&d\\
 r&\mathsf{op}_0&r,\ +I .
 \end{array}
\]
Here the addition on the last exit is performed once, when $T=0$.
The resulting $15$ labels have respectively $5,4,4,1,1$ tests
at the five primes.

To see how the table executes a program, suppose $C=v$ and $T=t$
on entry at $h$. The first two rows of the middle group transfer
one unit to $T$ per pair removed from $C$. The remaining two rows
transfer all of $T$ back, so at the selected exit
\begin{equation}\label{eq:bit}
 C=\lfloor v/2\rfloor+t,\qquad T=0,\qquad
 \text{exit}=D_{v\bmod 2}(h).
\end{equation}
With $t=0$ this reads one bit. In particular, $\mathsf{skip}$ with
$I=j$ discards $j$ blocks by the reader $d$ and then uses $r$
to count the ones of the next block in $I$. The tests at
$\mathsf{op}_0,\mathsf{op}_1,\mathsf{op}_2$ distinguish $0,1,2$ and
$3+j$. In the last case $I=j$ remains, and $\mathsf{fetch}$ first
empties $C$ and then loads $E$. For $\mathsf P,\mathsf Q$, the
increment of $I$ on success implements the skip. A mark is precisely
a return, followed by a restart with the resulting $X,Y$.
This description applies from $\mathsf{fetch}$ with $I=T=0$.
The proof of Lemma~\ref{lem:table}(2) treats arbitrary initial states.

\subsection{A positive integer and a label}

At label $i$ store the five counters as the exponents in a single
positive integer $m$. Write $j=(i,r)$ with $r=m\bmod\ell_i$.
The positive exit corresponds to $r=0$. Let $\mathcal J$ consist of
the two pairs with $i=\mathsf{op}_2$ and $r=1,2$.
For a pair $j$ let $i'(j)$ be the destination in the tables of
Section~\ref{sec:fixed}, with the exits $D_0,D_1$ resolved. Let $f_j$
be the product of the five primes raised to the indicated counter
changes, including the automatic decrement and omitting the load.
For instance the successful $\mathsf Q$ exit has $f_j=3\cdot11^2/7$.
Use the partial map
\begin{equation}\label{eq:cmult}
 (i,m)\longmapsto (i'(j),w_jm),\qquad
 w_j=\frac{f_j}{B}
 \begin{cases}
 z/q&\text{on a load},\\
 1&\text{otherwise}.
 \end{cases}
\end{equation}
A step is allowed exactly when $w_jm$ is an integer. A path is a
nonempty finite list of states with each successive pair related by
an allowed step. Count marks at all vertices, including the last, by
membership of $j$ in $\mathcal J$. Write $\mathcal M(a)$ for the
supremum of these counts over all paths.

For later use define $c_j=w_j\ell_i/\ell_{i'(j)}$. The bounds
$1/11\le f_j\le52$, $1/2<z/q\le1$ give
\begin{equation}\label{eq:c}
 2^{-26}\le c_j<1/8,\qquad q c_j\text{ is affine in }a\text{ over }\Q,
 \qquad Bq w_jm\in\Z .
\end{equation}
Indeed any nontrivial denominator of $f_j$ equals $\ell_i$ and
occurs only when $\ell_i\mid m$. The inequality $c_j<1/8$ will ensure contraction
on correctly simulated steps.

\begin{lemma}\label{lem:table}
The map \eqref{eq:cmult} has the following properties.
\begin{enumerate}
\item Every path starting at $(i,m)$ has at most $1+\val_{13}(m)$
vertices.
\item For $E=e(\mathfrak m)$ the numbers of marks are uniformly bounded
if and only if $N_{\mathfrak m}<\infty$. More precisely, in the
extended real numbers,
\[
 1+N_{\mathfrak m}\le\mathcal M(a)\le2+N_{\mathfrak m}.
\]
\item Multiplying all integers in a path by the same positive integer
congruent to $1$ modulo $M$ preserves the path relations and all pairs $j$.
The particular factor $Bq$ permits an additional step on every path.
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{(1)} Every allowed step decreases $\val_{13}(m)$ by at least
one, by \eqref{eq:parameter} and \eqref{eq:cmult}.

\textbf{(2)} The five valuations evolve as in Section~\ref{sec:fixed},
since $B,q$ are prime to $M$ and the load adds $\val_2(z)=E$
without changing any other stored exponent. At an arbitrary first mark
$I=0$, but $T$ can be nonzero. Before the next mark the interpreter
must complete a bit reading, and \eqref{eq:bit} then gives $T=0$.
At all subsequent marks $I=T=0$. Hence from the second mark onward,
each further mark requires a completed computation in Lemma~\ref{lem:fin}.
The requested signal indices increase by one at each such return.
This gives the stated bound.

For the lower bound start the interpreter at a mark with
$X=1$ and the other counters zero. The first level in
Lemma~\ref{lem:fin} is $k=0$. Thus, apart from the initial mark,
the interpreter returns once for each signal.
To realize any prescribed $s$ steps, multiply the starting integer
$11$ by $(Bq)^s$. After $k$ steps the integer has the form
$(Bq)^{s-k}m_k$ with $m_k$ integral. Indeed, $m_0=11$ and
$m_{k+1}=Bq w_jm_k$ is integral by \eqref{eq:c}, since the extra
powers preserve all residues. Thus each prescribed finite number of
these returns can be realized on an integer path.

\textbf{(3)} The congruence preserves $j$ and multiplication commutes
with each step. In particular the factor $Bq$ permits a further step
at the last vertex by \eqref{eq:c}.
\end{proof}

\section{One step in a flow with two angles and a scale}\label{sec:turns}

We now implement \eqref{eq:cmult} on $\T\times\T\times(0,\infty)$.
The first angle $t$ is a clock of unit speed, the second angle $p$
is a phase, and $n>0$ is the scale. At large initial scale the
first phase motion in a turn is a rotation by approximately $2\pi n$.
We encode $(i,m)$ by a scale whose fractional part specifies both
the label and the residue tested there. After the rotation we move the phase
toward a rationally specified angle. The return to phase zero
will change the scale.

\subsection{Reading the label and the residue}

Index the labels testing a fixed prime $\ell$ by $k=0,\ldots,k_\ell-1$
in the order of Section~\ref{sec:fixed}, with the four $d$ rows
before the four $r$ rows. Let $N_\ell=\ell k_\ell$ and use the
following signs.
\begin{equation}\label{eq:blocks}
 \begin{array}{c|ccccc}
 \ell&2&3&5&7&11\\ \hline
 N_\ell&10&12&20&7&11\\
 \epsilon_\ell&1&1&1&1&-1
 \end{array}
 \qquad K=\sum_\ell N_\ell=60.
\end{equation}
Put $\alpha_\ell=1/4$ for sign $1$ and $\alpha_\ell=3/4$ for sign $-1$.
For a label $i$ of index $k$ in its group define
\begin{equation}\label{eq:encode}
 d_i=\frac{k+\alpha_{\ell_i}}{N_{\ell_i}}-2,\qquad
 \rho(i,m)=\frac m{\ell_i}+d_i,\qquad
 r_j=2\pi\left(\frac r{\ell_i}+d_i\right)\bmod 2\pi
 \quad(j=(i,r)).
\end{equation}
Here $-2<d_i<-1$. We use $\rho(i,m)$ as a scale only when it
is positive. Multiplication as in Lemma~\ref{lem:table}(3) makes it
arbitrarily large. For every pair $j=(i,r)$ with destination label
$i'=i'(j)$ define an affine map on the real line by
\begin{equation}\label{eq:affine}
 \Psi_j(n)=c_j(n-d_i)+d_{i'} .
\end{equation}
An allowed step satisfies $\rho(i',w_jm)=\Psi_j(\rho(i,m))$.
We will also evaluate $\Psi_j$ before knowing whether $w_jm$ is integral.

For each $\ell$ the points $r_j/(2\pi)$ in this group are exactly
$(v+\alpha_\ell)/N_\ell$ for $0\le v<N_\ell$. These five grids
are disjoint. Indeed in lowest terms the powers of two in the
denominators are $8,16,16,4,4$, respectively. An intersection for
$12,20$ would give $5(4v+1)=3(4v'+1)$, impossible modulo four.
For $7,11$ it would require $11(4v+1)=7(4v'+3)$, again impossible.
The common denominator
\begin{equation}\label{eq:lattice}
 \Lambda=\mathop{\rm lcm}_{\ell}(4N_\ell)=18\,480=8M
 \quad\text{satisfies}\quad \gcd(\Lambda,Bq)=1.
\end{equation}
The least common multiple of any two $N_\ell$ is at most $220$.
Distinct points thus have distance at least $2\pi/880$ on $\T$,
and the same lower bound holds for their distances to $0,\pi$.
In particular the polynomial
\begin{equation}\label{eq:phase-test}
 E_0(p)=\prod_\ell(1-\epsilon_\ell\sin(N_\ell p))
\end{equation}
is nonnegative of trigonometric degree at most $K$ with precisely the
$K$ double zeros $\mathcal R=\{r_j\}$.

Figure~\ref{fig:grid} shows the order of the tests. The disks
indicate positive tests. The ticks, square and triangles indicate
zero tests, with a square for the load and triangles for the returns.
From left to right, each row consists of $\ell$ blocks of $k_\ell$
points, one block per residue, with $k$ increasing within each block.
For example
$\mathsf{op}_2$ has index $3$ in the row for $\ell=3$. Its two
marked phases are $29/48$ and $45/48$ of a turn.
\begin{figure}
\centering
\begin{tikzpicture}[x=9.65cm,y=.55cm,font=\small]
  \definecolor{phaseblue}{RGB}{22,99,163}
  \definecolor{eventred}{RGB}{185,59,20}
  \foreach \xx/\lab in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1} {
    \draw[black!25,densely dotted] (\xx,-.25)--(\xx,4.4);
    \node[above] at (\xx,4.4) {$\lab$};
  }
  \node[anchor=east] at (-.02,4.83) {$r_j/(2\pi)$};
  \foreach \yy/\lab/\primeid/\nn/\kk/\qq in
     {4/C/2/10/5/1,3/I/3/12/4/1,2/T/5/20/4/1,1/Y/7/7/1/1,0/X/11/11/1/3} {
    \node[anchor=east] at (-.02,\yy) {$\lab\ (\ell=\primeid)$};
    \draw[black!40] (0,\yy)--(1,\yy);
    \pgfmathtruncatemacro{\lastnode}{\nn-1}
    \foreach \j in {0,...,\lastnode} {
      \pgfmathsetmacro{\xx}{(4*\j+\qq)/(4*\nn)}
      \ifnum\j<\kk
        \fill[phaseblue] (\xx,\yy) circle[radius=2.2pt];
      \else
        \draw[black,line width=1.0pt] (\xx,\yy-.18)--(\xx,\yy+.18);
      \fi
    }
  }
  \foreach \xx in {29/48,45/48} {
    \fill[eventred] ({\xx},3) ++(0,3.8pt)--++(3.6pt,-6.7pt)
                                    --++(-7.2pt,0)--cycle;
  }
  \fill[eventred] ({21/40},4) ++(-3pt,-3pt) rectangle ++(6pt,6pt);
\end{tikzpicture}
\caption{Phase nodes in fractions of a turn, grouped by the counter tested.}
\label{fig:grid}
\end{figure}

\subsection{Rational interpolation for the return to zero}

A real trigonometric polynomial with rational coefficients will mean a
polynomial in $\sin p,\cos p$ over $\Q$. All angle choices below are
fixed independently of $a$. Let $\delta=10^{-3}$ and choose $a_j,\beta_j$
in $(0,2\pi)$ with rational half-angle sines and cosines so that
\begin{equation}\label{eq:targets}
 |a_j-r_j|<\delta/8,\qquad
 |\beta_j-(r_j+2\pi/2640)|<\delta/8 ,
\end{equation}
using representatives $0<r_j<2\pi$. These choices can be made
effectively. For a target $\gamma$ approximate $\tan(\gamma/4)$
by a positive rational $v$. Then $4\arctan v$ has half-angle
coordinates $((1-v^2)/(1+v^2),2v/(1+v^2))$ and derivative in $v$
at most four.

Use the products and cardinal functions
\begin{equation}\label{eq:grid}
 S_U(p)=\prod_{\theta\in U}2\sin\frac{p-\theta}{2},\qquad
 l_\theta(p)=
 \left(\frac{S_{\mathcal V\setminus\{\theta\}}(p)}
 {S_{\mathcal V\setminus\{\theta\}}(\theta)}\right)^2,\qquad
 \mathcal V=\{0\}\cup\{a_j\}.
\end{equation}
Thus $l_\theta$ equals one at $\theta\in\mathcal V$ and vanishes at the
other nodes. Even products in \eqref{eq:grid} are rational
trigonometric polynomials, by pairing their half-angle factors.

We use $A$ for the phase velocity up to a positive factor, $h,k$
to change scale, and $R$ to count marks. Define
\begin{equation}\label{eq:hr}
 \begin{aligned}
 A&=S_{\{a_j\}\cup\{\beta_j\}},&
 R&=\frac{3}{2B}\sum_{j\in\mathcal J} l_{a_j},\\
 h&=q l_0+\sum_j q c_j l_{a_j},&
 k&=5q l_0+\sum_j q(5+d_{i'(j)}-c_jd_i)l_{a_j}.
 \end{aligned}
\end{equation}
Here $i$ in each summand is the first entry of $j$.
All four polynomials have degree at most $K$ and their coefficients
are affine in $a$. The first two are independent of $a$.
For $J(n,p)=nh(p)+k(p)$, \eqref{eq:affine} gives
\begin{equation}\label{eq:values}
 \begin{aligned}
 J(n,a_j)&=q(\Psi_j(n)+5), & J(n,0)&=q(n+5),\\
 \frac{R(a_j)}{h(a_j)}&=\frac1q\,\mathbf 1_{\mathcal J}(j).
 \end{aligned}
\end{equation}
Indeed a marked step has $c_j=3/(2B)$. Thus a return from $a_j$
to zero at constant $J$ would implement \eqref{eq:affine} exactly
whenever its endpoint scale is positive.

We need bounds uniform in $a$ for the phase velocities and tests.
Primes on the trigonometric polynomials denote phase derivatives. Put
\begin{equation}\label{eq:L}
 L=2^{4096},\qquad A_q=qA/h,\qquad E_q=qE_0/h.
\end{equation}

\begin{lemma}\label{lem:grid}
At every phase,
\begin{align*}
 q/L&\le h\le k\le Lq,&
 |h'|,|k'|&\le Lh,&
 |A_q|, R, |R'|&\le L,\qquad R\ge0,\\
 L^{-1}\dist(p,\mathcal R)^2&\le E_q(p)\le L\dist(p,\mathcal R)^2 .
\end{align*}
On $[r_j-\delta,r_j+\delta]$ the velocity $A_q$ points toward
$a_j$ with $|A_q(p)|\ge |p-a_j|/L$. On $[-\pi+\delta,\pi-\delta]$
the velocity $-\sin p$ points toward zero with
$|\sin p|\ge |p|/L$.
\end{lemma}
\begin{proof}
For $|x|\le\pi$ use $2|x|/\pi\le 2|\sin(x/2)|\le |x|$.
Points of $\mathcal V$ have mutual distances greater than $5\delta$.
In the product omitting a nearest node, all factors have modulus
between $2^{-11}$ and $2$. This also holds in every denominator
in \eqref{eq:grid}. Hence $l_\theta\le2^{1440}$ always and a
nearest node has $l_\theta\ge 2^{-1440}$. By \eqref{eq:c} and
$3\le5+d_{i'}-c_jd_i\le5$,
\[
 2^{-1466}\le h/q\le k/q\le2^{1450},\qquad 0\le R\le2^{1450}.
\]
For a trigonometric polynomial of degree $K$ the derivative norm
is at most $K(K+1)$ times the supremum norm, by bounding each Fourier
coefficient by that norm. Also $|A|\le2^{120}$. This gives the
first set of bounds.

Each factor in \eqref{eq:phase-test} is $1-\cos(N_\ell x)$ where $x$
is the distance to the nearest node of its grid. It lies between
$2N_\ell^2 x^2/\pi^2$ and $N_\ell^2 x^2/2$. Apart from a grid
containing a nearest node of $\mathcal R$, all these distances
are at least $3\delta$. The corresponding four factors lie in
$[2^{-20},2]$, which gives the bounds on $E_q$.

The zeros of $A$ alternate, starting with an $a_j$ to the right of
zero, and $A(0)>0$. Each $a_j$ is therefore attracting. In the
interval stated for $A_q$ all the other factors in $A$ have modulus
at least $2^{-11}$ by \eqref{eq:targets} and the separation of
$\mathcal R$. The remaining factor has modulus at least
$2|p-a_j|/\pi$. Together with the upper bound on $h/q$ this proves
the speed estimate. The last assertion follows by the sine bound
at zero and at $\pm\pi$.
\end{proof}
\subsection{Six pulses with a common denominator}

The rotation, the two phase motions and the three measurements must
occur at different times. We localize their effects near six centers
$t_i\in[0,2\pi)$, now using $i$ as a clock index. The following
table specifies the centers by their half-angle coordinates.
\begin{center}
\begin{tabular}{ccl}
\toprule
$i$ & $(\cos(t_i/2),\sin(t_i/2))$ & action\\
\midrule
1 & $(1,0)$ & test proximity to phase zero\\
2 & $(4/5,3/5)$ & rotate by approximately $2\pi n$\\
3 & $(3/5,4/5)$ & test proximity to $\mathcal R$\\
4 & $(0,1)$ & move toward $a_j$\\
5 & $(-3/5,4/5)$ & count a mark\\
6 & $(-4/5,3/5)$ & return toward zero and change the scale\\
\bottomrule
\end{tabular}
\end{center}
The windows $W_i=[t_i-1/8,t_i+1/8]$ are disjoint and lie inside
the turn $[-1/4,2\pi-1/4]$. We translate the turn and its windows
together by integer multiples of $2\pi$. Write
\begin{equation}\label{eq:pulse}
 \begin{aligned}
 g_i(t)&=2(1-\cos(t-t_i)),&
 G_*&=\prod_i g_i,& G_i&=\prod_{j\ne i}g_j,\\
 C_i&=\sqrt{G_i(t_i)},&
 \sigma&=L^{-20}n^{-5},&
 P_i(t,n)&=\frac{2\sigma G_i(t)}{C_i(G_*(t)+\sigma^2)} .
 \end{aligned}
\end{equation}
Each $C_i$ is rational and positive since
$\sqrt{g_j(t_i)}=2|\sin((t_i-t_j)/2)|$.
The pulses are nonnegative. The factor $G_i$ suppresses the other
five peaks without introducing more denominators.

\begin{lemma}\label{lem:pulse}
For fixed $n>0$,
\begin{align}
 P_i&\le L/\sigma,\qquad
 P_i\le L\sigma\ \text{off }W_i,\qquad
 \left|\int_{W_i}P_i(t,n)\,\dd t-2\pi\right|\le L\sigma .
 \label{eq:tail}
\end{align}
Where $P_i>0$ we have $|\partial_{\log n}\log P_i|\le5$.
The set of $t$ with $P_i(t,n)=0$ is independent of $n$.
\end{lemma}
\begin{proof}
The chord lengths between centers are at least $14/25$, as follows
by taking the determinants of the half-angle pairs in the table.
On $W_i$ each of the other five chord lengths from $t$ is thus
greater than $1/4$. Hence
\[
 2^{-20}\le G_i\le 2^{10},\qquad
 |G_i'|\le 5\cdot2\cdot4^4<2^{12},\qquad 2^{-10}\le C_i\le2^5.
\]
The upper bound on $G_i$ holds everywhere. Off $W_i$, $g_i>2^{-8}$.
Using first $G_*+\sigma^2\ge\sigma^2$ and then
$G_*+\sigma^2\ge g_iG_i$ gives the two pointwise estimates.
The logarithmic derivative in $n$ is
$-5(1-2\sigma^2/(G_*+\sigma^2))$ wherever defined.

To compute the mass, put $x=t-t_i$, $v=\sigma/C_i$ and compare
$P_i$ on $W_i$ with $P^*=2v/(g_i+v^2)$. There,
\[
 P_i=\frac{2v}{g_i+v^2 b_i},\qquad
 b_i=\frac{C_i^2}{G_i(t)}\ge2^{-30},\qquad
 |b_i-1|\le2^{32}|x|.
\]
Since $g_i\ge x^2/4$,
\[
 |P_i-P^*|\le 2^{65}\frac{v^3 |x|}{(x^2+v^2)^2}.
\]
The right hand side integrates over the line to $2^{65}v$.
By the substitution $\tan(x/2)$ on $(-\pi,\pi)$, the integral of
$P^*$ over a period is $2\pi/\sqrt{1+v^2/4}$, within $2\pi v$
of $2\pi$. The omitted part outside $W_i$ has mass at most
$2\pi\,2^9 v$. As $v\le2^{10}\sigma$, the mass estimate follows.
\end{proof}

\subsection{Evolution and output}

We use the full pulses, including their tails outside the windows.
Primes on $n,p$ denote derivatives in clock time. The evolution
equations are
\begin{equation}\label{eq:ode}
 \begin{aligned}
 V&=-nP_6\sin p,\\
 p'&=nP_2+nP_4 A_q(p)+V,\\
 n'/n&=\frac{nh'(p)+k'(p)}{h(p)}P_6\sin p .
 \end{aligned}
\end{equation}
The cancellation needed on $W_6$ is
\begin{equation}\label{eq:cancel}
 \frac{\dd}{\dd t}J(n,p)=(nh'(p)+k'(p))(p'-V).
\end{equation}
We record the output per unit of clock time as
\begin{equation}\label{eq:reward}
 \begin{aligned}
 b(t,p,n)&=P_5\,\frac{R(p)}{h(p)}-L^{500}\mathcal D(t,p,n),\\
 \mathcal D(t,p,n)&=\frac1{1+n}
       +n^3\big[P_1(1-\cos p)+P_3 E_q(p)\big].
 \end{aligned}
\end{equation}
The two angular tests compare the phase with zero before the rotation
and with $\mathcal R$ afterwards. The cubic weight will detect
inconsistencies on the scale $1/q$ at large $n$. The first loss
$1/(1+n)$ controls the remaining scales and small positive errors
on unmarked turns. The occurrences of $h$ in the denominators
in \eqref{eq:L}, \eqref{eq:ode} and \eqref{eq:reward} allow a single
time change to give coefficients affine in $a$.

\section{Arbitrary segments and prescribed finite paths}\label{sec:estimates}

The equations in Section~\ref{sec:turns} are defined for all phases
and positive scales, including those unrelated to computation.
We first give estimates uniform over this entire domain. We then
approximate any fixed finite path by trajectories with increasing
initial scale. Write $\xi,p_0$ for the scale and phase at the start
of a turn and $n_+,p_+$ for their final values. Put $U=L^{64}/q$.

\subsection{Variation within a turn}

The large peaks of the pulses could in principle cause rapid escape
of the scale. The identity \eqref{eq:cancel} controls the only time
interval where the evolution of $n$ has a large coefficient.

\begin{lemma}\label{lem:uniform}
Solutions of \eqref{eq:ode} exist for all clock times in both directions.
Let $I$ be any closed subinterval of a turn, and let $\xi$ be the
scale at either endpoint of $I$. Then for all $t\in I$,
\begin{equation}\label{eq:comp}
 L^{-3}(1+\xi)\le1+n\le L^3(1+\xi),\qquad
 \int_I P_5 R/h\,\dd t\le U .
\end{equation}
\end{lemma}
\begin{proof}
Off $W_i$, Lemma~\ref{lem:pulse} gives
\begin{equation}\label{eq:smalltail}
 nP_i\le Ln\min(\sigma,\sigma^{-1})\le L^{-3}
\end{equation}
by splitting at $n=L^{-4}$. Off $W_6$, by Lemma~\ref{lem:grid},
\[
 |(\log(1+n))'|\le L nP_6\le L^{-2}.
\]
On $W_6$, $J\ge(1+n)h$, so \eqref{eq:cancel} gives
$|(\log J)'|\le L|p'-V|\le2/L$.
Since $q/L\le J/(1+n)\le Lq$ and the subinterval meets $W_6$
in at most one interval, the ratio of two values of $1+n$ lies
between $(L^2\exp(4\pi/L))^{-1}$ and $L^2\exp(4\pi/L)<L^3$.
On bounded ranges of $n$, the right hand side for $(\log n)'$
is bounded as well, by $P_6\le L^{21} n^5$. Thus iteration over
finitely many turns precludes either boundary of $(0,\infty)$
in finite time.

If $\xi\le L^4$, then $n\le L^8$, so $P_5\le L^{61}$.
For $\xi\ge L^4$ the first estimate in \eqref{eq:comp} gives
\begin{equation}\label{eq:compare}
 \xi/L^4\le n\le L^4\xi,\qquad
 L^{-20}P_i(t,\xi)\le P_i(t,n)\le L^{20}P_i(t,\xi)
\end{equation}
by the logarithmic derivative in Lemma~\ref{lem:pulse}.
The integral of $P_i(t,\xi)$ over the turn is less than eight
by \eqref{eq:tail}. In either case $R/h\le L^2/q$ proves
the integral bound in \eqref{eq:comp}.
\end{proof}

\subsection{The phase tests and rounding}

The tests are evaluated approximately on a moving trajectory.
We first compare the two sampled phases with their ideal values,
using only a lower bound on the initial scale.

\begin{definition}\label{def:good}
A full turn is \emph{large} if $\xi\ge L^{200}\sqrt q$.
It is \emph{good} if it is large and
\begin{equation}\label{eq:good}
 D_0=\dist(p_0,0)^2+\dist(p_0+2\pi\xi,\mathcal R)^2
 < L^{-12}q^{-2}.
\end{equation}
All other full turns are \emph{bad}.
\end{definition}

On a good turn the second ideal phase specifies a unique nearest $r_j$.
For $j=(i,r)$ it follows from \eqref{eq:encode} that there is a unique
positive integer $m\equiv r\bmod\ell_i$ such that
\begin{equation}\label{eq:near}
 |\xi-\rho(i,m)|\le L^{-6}/q .
\end{equation}
Indeed $2\pi\xi$ is within $2L^{-6}/q$ of $r_j$ on the circle, and
$\xi$ is large. Call $(i,m)$ the state of the turn and count it as
marked if $j\in\mathcal J$.

\begin{lemma}\label{lem:early}
On every large turn,
\begin{align}
 \left|\log(n/\xi)\right|&\le \xi^{-4}\quad\text{before }W_6,\nonumber\\
 \left|\int_{W_i} P_i(t,n(t))\,\dd t-2\pi\right|
     &\le 100\xi^{-4}\quad (1\le i\le5),\label{eq:early}\\
 \dist(p,p_0)&\le \xi^{-4}\quad\text{on }W_1,\nonumber\\
 \dist(p,p_0+2\pi\xi)&\le L\xi^{-3}
       \quad\text{from the end of }W_2\text{ to the start of }W_4 .
 \label{eq:post}
\end{align}
\end{lemma}
\begin{proof}
From \eqref{eq:tail} and \eqref{eq:compare} we have, off $W_i$,
\begin{equation}\label{eq:tailscaled}
 P_i\le L\xi^{-5},\qquad
 nP_i\le L^{-3}\xi^{-4},\qquad n^3P_i\le L^{-11}\xi^{-2}.
\end{equation}
Write $v_2=nP_2$, $v_4=nP_4 A_q$ and $v_6=V$ for the terms of $p'$.
Off $W_6$ we have $|(\log n)'|\le2L nP_6$ since $n\ge1$.
On $W_6$ use $|(\log J)'|\le L(nP_2+LnP_4)$. Taking complements
within the turn, \eqref{eq:tailscaled} gives
\begin{equation}\label{eq:integrated}
 \begin{aligned}
 &\sum_{i=2,4,6}\int_{W_i^c}|v_i|\,\dd t
 +\int_{W_6^c}|(\log n)'|\,\dd t+\int_{W_6}|(\log J)'|\,\dd t\\
 &\qquad\le 2\pi(2+4L+L^2)L^{-3}\xi^{-4}\le\xi^{-4}.
 \end{aligned}
\end{equation}
This proves the scale estimate and the estimate on $W_1$.

Until $W_6$, replacing $P_i(t,\xi)$ by $P_i(t,n(t))$ changes it
by at most $10\xi^{-4}P_i(t,\xi)$ by Lemma~\ref{lem:pulse}.
The constant-scale mass on $W_i$ differs from $2\pi$ by at most
$L^{-19}\xi^{-5}$, proving \eqref{eq:early}. Also
$|n-\xi|\le 2\xi^{-3}$ there. Therefore
\[
 \left|\int_{W_2} nP_2\,\dd t-2\pi\xi\right|
 \le 8\cdot 2\xi^{-3}+100\xi^{-3}.
\]
The phase contributions outside their own windows give in addition
at most $\xi^{-4}$, proving \eqref{eq:post}.
\end{proof}

We next control the return to zero and the new scale. It is essential
to recover both the next label and the integrality required in
\eqref{eq:cmult}.

\begin{lemma}\label{lem:track}
On a good turn with state $(i,m)$ and $j=(i,m\bmod\ell_i)$,
\begin{align}
 \dist(p,a_j)&\le 3\xi^{-4}\quad\text{on }W_5,\nonumber\\
 \dist(p_+,0)&\le3\xi^{-4},\qquad
 |n_+-\Psi_j(\xi)|\le L^3\xi^{-3},\qquad
 n_+\le \xi/2 .\label{eq:track}
\end{align}
Two consecutive good turns have states related by an allowed step of
\eqref{eq:cmult}.
\end{lemma}
\begin{proof}
We first control the two motions toward attracting phases, then the
change of scale and finally the arithmetic of the two states.

\textbf{Step 1. Attraction.}
On $W_\nu$ for $\nu=4,6$, write $p'=nP_\nu f(p)+e_\nu$ with $f=A_q$
or $-\sin$, respectively. By \eqref{eq:integrated},
$\int_{W_\nu}|e_\nu|\le\xi^{-4}$. The phase enters $W_4$ within
$L^{-6}/q+L\xi^{-3}<\delta/2$ of $r_j$.
As long as the phase is in the interval of Lemma~\ref{lem:grid},
it stays between its entry point and its target, up to $\xi^{-4}$
on either side. Indeed beyond either endpoint of this smaller
interval, the outward part of the velocity is at most $|e_\nu|$.
By continuity the phase cannot exit the interval of attraction.

By \eqref{eq:compare} and the lower bound on the constant-scale mass
in \eqref{eq:tail},
\[
 \int_{W_\nu} nP_\nu\,\dd t\ge \xi/L^{24}.
\]
The distance $d$ to the target satisfies
$d'\le -nP_\nu d/L+|e_\nu|$ almost everywhere. At exit,
\[
 d\le 2\pi \exp(-\xi/L^{25})+\xi^{-4}\le2\xi^{-4},
\]
using $\exp(-x)\le8!\,x^{-8}$ and $\xi^4\ge L^{800}$.
The additional phase motion before $W_6$ is at most $\xi^{-4}$,
which proves the bound on $W_5$ and at entry to $W_6$.
Since $a_j$ has distance greater than $5\delta$ from $\pi$, this
entry lies strictly inside the stated reset interval with margin
greater than $\delta$, on the appropriate lift. The same argument
there and the remaining phase motion give the bound on $p_+$.

\textbf{Step 2. The scale.}
At both ends of $W_6$ the errors in phase relative to $a_j,0$
are at most $3\xi^{-4}$. We have
$|\partial_p\log J|\le L$ and $0<\partial_{\log n}\log J\le1$.
Hence \eqref{eq:values} and \eqref{eq:integrated} give
\[
 \left|\log\frac{n_++5}{\Psi_j(\xi)+5}\right|
 \le (6L+1)\xi^{-4}\le L^2\xi^{-4}.
\]
Here the changes of $\log n$ before and after $W_6$ account for
replacing the endpoint scales there by $\xi$ and $n_+$.
Since $0<\Psi_j(\xi)+5\le \xi$, the error estimate in
\eqref{eq:track} follows. Also $c_j<1/8$ and $|d_i|<2$, so
$n_+\le \xi/2$.

\textbf{Step 3. Exact adjacency.}
Suppose the immediately following turn is good with state $(i'',m')$. With $i'=i'(j)$,
\eqref{eq:near} and \eqref{eq:track} imply
\[
 \left|\rho(i'',m')-\left(\frac{w_j m}{\ell_{i'}}+d_{i'}\right)\right|
 \le (1+c_j)L^{-6}/q+L^3\xi^{-3}<\frac1{\Lambda Bq}.
\]
Both terms lie in $(\Lambda Bq)^{-1}\Z$ by \eqref{eq:c} and
\eqref{eq:lattice}, so they are equal. By \eqref{eq:encode},
$\Lambda\rho(i'',m')$ and $\Lambda d_{i'}$ are integers. Hence
\[
 \Lambda w_jm
 =\ell_{i'}(\Lambda\rho(i'',m')-\Lambda d_{i'})\in\Z .
\]
Since $Bq w_jm$ is integral and $\gcd(\Lambda,Bq)=1$,
we have $w_jm\in\Z$. Now both fractional parts are nodes of the
disjoint grids in \eqref{eq:encode}, so $i''=i'$, and equality
of the scales gives $m'=w_jm$.
\end{proof}
\subsection{A loss that covers the next run of good turns}

A bad turn can leave the system near a state from which many marks
are possible. Lemma~\ref{lem:table}(1) bounds their number in terms
of the integer at that state. We first estimate the loss on a single
bad turn as a function of its initial scale $\xi$. In the proof of
Proposition~\ref{prop:turn}(1) we compare this loss with the gain
over the entire run of good turns that follows.

\begin{lemma}\label{lem:charge}
The integral of $b$ on an unmarked good turn is nonpositive.
On a bad turn it is at most
\begin{equation}\label{eq:charge}
 -2UL^4(1+\xi).
\end{equation}
\end{lemma}
\begin{proof}
Every turn satisfies
\begin{equation}\label{eq:baseline}
 \int\mathcal D\,\dd t\ge\frac1{L^3(1+\xi)}
\end{equation}
by \eqref{eq:comp}. On an unmarked good turn $R(a_j)=0$, and
$R\le3L\xi^{-4}$ throughout $W_5$ by \eqref{eq:track}.
The mass bound \eqref{eq:early} on $W_5$ and the tail estimate
\eqref{eq:tailscaled} outside give
\[
 \int P_5 R/h\,\dd t
 \le (24 L^2\xi^{-4}+2\pi L^3\xi^{-5})/q.
\]
This is at most $L^{500}/(L^3(1+\xi))$, so \eqref{eq:baseline}
gives the first assertion.

On a large bad turn at least one ideal distance in \eqref{eq:good}
is at least $L^{-6}/(\sqrt 2\,q)$. The actual distance on the
corresponding window $W_1$ or $W_3$ is at least $L^{-6}/(2q)$
throughout, by Lemma~\ref{lem:early} and $L\xi^{-3}<L^{-6}/(10q)$.
The corresponding trigonometric factor in \eqref{eq:reward} is
at least $1/L$ times this squared distance. On the window we
have $n\ge\xi/2$ and pulse mass greater than one. Hence
\begin{equation}\label{eq:badlarge}
 \int\mathcal D\,\dd t\ge L^{-14}\xi^3/q^2.
\end{equation}
For $\xi\ge L^{200}\sqrt q$ use \eqref{eq:badlarge} and
$\xi^2\ge L^{400}q$. For smaller $\xi$ use \eqref{eq:baseline}
and $(1+\xi)^2\le4L^{400}q$. In both cases a bad turn satisfies
\[
 L^{500}\int\mathcal D\,\dd t\ge3L^{68}(1+\xi)/q=3UL^4(1+\xi).
\]
Subtracting this loss from the upper bound $U$ in
Lemma~\ref{lem:uniform} gives \eqref{eq:charge}.
\end{proof}

\subsection{Realizing finite paths and bounding the gain on arbitrary segments}

To approximate an entire path we will bound the error in the output
on each turn by a constant times $1/\xi$. Since $n_+\le \xi/2$ on
good turns, we can sum the bounds backwards from the last turn.

\begin{lemma}\label{lem:padding}
Let $(i_s,m_s)$, $0\le s\le l$, be a path of $l\ge1$ steps with
pairs $j_s=(i_s,m_s\bmod\ell_{i_s})$. Choose an integer
$\kappa\equiv1\bmod M$ with $\kappa\ge44L^{600}q$. Start at
$t=-1/4$, $p_0=0$, $n_0=\rho(i_0,\kappa m_0)$. Then
\begin{equation}\label{eq:limit}
 \left|\int_{-1/4}^{2\pi l-1/4} b(t,p(t),n(t))\,\dd t
   -\frac{2\pi}{q}\sum_{s=0}^{l-1}\mathbf 1_{\mathcal J}(j_s)\right|
 \le\frac{44L^{506}}{\kappa}.
\end{equation}
\end{lemma}
\begin{proof}
Put $\bar n_s=\rho(i_s,\kappa m_s)$. By Lemma~\ref{lem:table}(3)
the pairs are unchanged, and $\bar n_{s+1}=\Psi_{j_s}(\bar n_s)$.
Moreover $\bar n_s\ge\kappa/11-2>\kappa/22+1$.
At time $2\pi s-1/4$ we claim that
\begin{equation}\label{eq:padding}
 n_s\ge\kappa/22,\qquad |n_s-\bar n_s|\le L^4 n_s^{-3},\qquad
 \dist(p_s,0)\le3 n_s^{-4}.
\end{equation}
The claim holds at $s=0$. Suppose it holds at $s<l$ and write
$\xi=n_s$. The two ideal distances in \eqref{eq:good} are bounded
by $3\xi^{-4}$ and $3\xi^{-4}+2\pi L^4\xi^{-3}$, respectively.
Since $\xi\ge L^{600}q$, we have $D_0\le2L^{10}\xi^{-6}<L^{-12}q^{-2}$.
This is a good turn with state $(i_s,\kappa m_s)$.
By \eqref{eq:track},
\[
 |n_{s+1}-\bar n_{s+1}|
 \le (L^3+c_{j_s}L^4)\xi^{-3}\le L^4\xi^{-3}<1 .
\]
Thus $n_{s+1}\ge\kappa/22$. Since $n_{s+1}\le\xi/2$, this estimate
and the phase bound in \eqref{eq:track} prove \eqref{eq:padding}.

Fix any $s<l$ and write $\xi=n_s$ again.
On $W_1,W_3$ the respective tested distances are at most $L^5\xi^{-3}$
by Lemma~\ref{lem:early}. The trigonometric factors are at most
$L^{11}\xi^{-6}$ there and at most $\pi^2 L$ everywhere. Using
$n\le2\xi$ before $W_6$, \eqref{eq:comp}, \eqref{eq:early}
and \eqref{eq:tailscaled}, we obtain on the whole turn
\[
 \int\mathcal D\,\dd t
 \le \frac{2\pi L^3}{\xi}
    +2(2\xi)^3\cdot 8 L^{11}\xi^{-6}
    +4\pi^3 L^{-10}\xi^{-2}
 \le L^5/\xi .
\]
By Lemma~\ref{lem:grid}, $|(R/h)'|\le L^4/q$. On $W_5$ use
\eqref{eq:track} and the mass estimate \eqref{eq:early}. With
\eqref{eq:tailscaled} on the complement, this gives
\[
 \left|\int P_5 R/h\,\dd t-\frac{2\pi}q\mathbf 1_{\mathcal J}(j_s)\right|
 \le\frac{(24L^4+100)\xi^{-4}+2\pi L^3\xi^{-5}}q .
\]
The error for $b$ is therefore at most $L^{506}/\xi$. Finally
$\sum_{s<l}1/n_s\le 2/n_{l-1}\le44/\kappa$, proving \eqref{eq:limit}.
\end{proof}

Let $\mathcal S(q)$ be the supremum of the integral of $b$ over
all forward segments of \eqref{eq:ode}, with clock, phase and scale
all free at the start. We now compare this supremum with the numbers
of marks in Lemma~\ref{lem:table}.
Figure~\hyperlink{turn-counts}{\ref*{fig:segments}} shows the grouping of turns
for the upper bound and the extra step for the lower bound.

\begin{prop}\label{prop:turn}
For every $a\in\N$ the following assertions hold.
\begin{enumerate}
\item On each forward solution the integral of $b$ from its initial
time to $t$ tends to $-\infty$ as $t\to\infty$.
\item The supremum $\mathcal M(a)$ of the mark counts satisfies
\begin{equation}\label{eq:comparison}
 \frac{2\pi}{q}\mathcal M(a)\le \mathcal S(q)
 \le \frac{L^{64}}{q}\big(2+\mathcal M(a)\big).
\end{equation}
\end{enumerate}
\end{prop}
\begin{proof}
\textbf{(1)} A segment contains at most two incomplete turns, whose
combined contribution is bounded above by $2U$. Partition the full
turns into an initial run of good turns and groups, each a bad turn
followed by all consecutive good turns up to the next bad turn or the end. Runs of length zero are permitted.

A nonempty run of good turns gives a path by Lemma~\ref{lem:track}.
If it starts with integer $m$, it contributes at most
$U(1+\val_{13}(m))$ by Lemmas~\ref{lem:uniform}, \ref{lem:charge}
and \ref{lem:table}. If it follows a bad turn starting at scale
$\xi$, its own starting scale $\zeta$ satisfies
$1+\zeta\le L^3(1+\xi)$. By \eqref{eq:near},
\[
 1+\val_{13}(m)\le1+m\le1+11(\zeta+3)\le L^4(1+\xi).
\]
Thus each group, including a final truncated group, contributes
at most $-U$ by \eqref{eq:charge}. Every run of good turns is finite
since $n_+\le\xi/2$ and $\xi\ge L^{200}\sqrt q$ on such turns. An infinite forward
solution therefore has infinitely many bad turns. Its initial run
contributes a fixed finite amount. This proves convergence to $-\infty$.

\textbf{(2)} The initial run has at most $\mathcal M(a)$ marks,
so its output is at most $U\mathcal M(a)$. The incomplete turns
contribute at most $2U$ and all remaining groups have nonpositive
output. This proves the upper bound in \eqref{eq:comparison}.

For the lower bound take any path and multiply its integers by $Bq$.
By Lemma~\ref{lem:table}(3) one more step can now be appended.
Every original mark, including one at the last vertex, is counted
in \eqref{eq:limit} for this extended path. Letting $\kappa$ tend to
infinity through $1$ modulo $M$ and then taking the supremum over
paths proves the lower bound.
\end{proof}

\begin{figure}
\centering
\MakeLinkTarget*{turn-counts}
\begin{tikzpicture}[x=1.37cm,y=1cm,font=\small,
  segment bracket/.style={line width=.55pt,line cap=round,line join=round},
  path arrow/.style={->,>=stealth,line width=.8pt}]
  \definecolor{turnblue}{RGB}{22,99,163}
  \definecolor{turnred}{RGB}{185,59,20}
  \node[anchor=west,inner sep=0pt] at (0,1.04)
    {\textbf{(a)} Upper bounds on $\int b\,\dd t$ along a clock segment};
  \node[anchor=east,inner sep=0pt] at (10,1.04) {clock time $t\longrightarrow$};
  \foreach \x/\turnname/\turncolor in
    {0/partial/black!5,1/good/turnblue!11,2/good/turnblue!11,
     3/bad/turnred!22,4/good/turnblue!11,5/good/turnblue!11,
     6/bad/turnred!22,7/bad/turnred!22,8/good/turnblue!11,9/partial/black!5}{
    \fill[\turncolor] (\x,0) rectangle ++(1,.61);
    \node at (\x+.5,.305) {\turnname};
  }
  \draw[segment bracket] (0,0) rectangle (10,.61);
  \foreach \x in {1,...,9} \draw[segment bracket] (\x,0)--(\x,.61);
  \foreach \lo/\hi/\bound in
    {0/1/U,1/3/{U\mathcal M(a)},3/6/{-U},6/7/{-U},7/9/{-U},9/10/U}{
    \draw[segment bracket] (\lo+.05,-.1)--++(0,-.11)--(\hi-.05,-.21)--++(0,.11);
    \node at ({(\lo+\hi)/2},-.49) {$\le\bound$};
  }
  \node[anchor=west,inner sep=0pt] at (0,-1.12)
    {\textbf{(b)} Multiplying the integers along a path by $Bq$ permits one more step};
  \node (first) at (.5,-1.92) {$j_0$};
  \node (dots) at (2.3,-1.92) {$\cdots$};
  \node (prev) at (4.1,-1.92) {$j_{l-1}$};
  \node[draw=turnred,fill=turnred!8,line width=.8pt,inner sep=4pt]
    (last) at (6.4,-1.92) {$j_l\in\mathcal J$};
  \node (extra) at (9.45,-1.92) {$j_{l+1}$};
  \draw[path arrow] (first)--(dots);
  \draw[path arrow] (dots)--(prev);
  \draw[path arrow] (prev)--(last);
  \draw[path arrow,dashed] (last)--node[above]{extra step}(extra);
  \draw[segment bracket] (.1,-2.34)--++(0,-.12)--(7.15,-2.46)--++(0,.12);
  \node at (3.625,-2.78) {pairs tested in \eqref{eq:limit} for each admissible $\kappa$};
\end{tikzpicture}
\caption{Counting marks in Proposition~\ref{prop:turn} (schematic).}
\label{fig:segments}
\end{figure}

\section{A homogeneous field on two coordinate planes}\label{sec:realization}

Rotations in two orthogonal planes realize the two angular motions
in \eqref{eq:ode}. The ratio of squared radii gives the scale and the
common dilation records the output in \eqref{eq:reward}.

\subsection{The clock and the radial derivative}

Write $Y=(x,y,u,v)$, $S=x^2+y^2$, $w=u^2+v^2$ and $Z=S+w$.
On $\Omega=\{S w>0\}$ the clock angle $t$ is distinct from the
physical time of the polynomial field. Put
\begin{equation}\label{eq:coord}
 t=2\arg(x+\ii y),\qquad p=2\arg(u+\ii v),\qquad n=S/w .
\end{equation}
The sines and cosines are rational functions of $Y$. In particular,
$(\cos p,\sin p)=(u^2-v^2,2uv)/w$.
Write $V_p,V_n$ for the right hand sides of the equations for
$p',n'/n$ in \eqref{eq:ode}. Consider the rational field
\begin{equation}\label{eq:world}
 F^0=
 \begin{pmatrix}
 (b+wV_n/(2Z))x-y/2\\
 (b+wV_n/(2Z))y+x/2\\
 (b-SV_n/(2Z))u-vV_p/2\\
 (b-SV_n/(2Z))v+uV_p/2
 \end{pmatrix}.
\end{equation}
In the time of $F^0$, the two angles have speeds $1,V_p$. Also
\[
 \frac{S'}{S}=2b+\frac{w}{Z}V_n,\qquad
 \frac{w'}w=2b-\frac{S}{Z}V_n .
\]
Hence $n'/n=V_n$ and $Z'/(2Z)=b$. Subtracting $bY$ from $F^0$
preserves the angle and scale equations and gives a field tangent
to the sphere. Conversely, for any segment of \eqref{eq:ode}, real
lifts of the angles give a segment of this tangent field via
\begin{equation}\label{eq:inverse}
 (x,y)=\sqrt{\frac{n}{1+n}}\,(\cos(t/2),\sin(t/2)),\qquad
 (u,v)=\frac{(\cos(p/2),\sin(p/2))}{\sqrt{1+n}} .
\end{equation}

\subsection{Clearing all denominators}

The six pulses have a common denominator even after the substitution
\eqref{eq:coord}. Put
\begin{equation}\label{eq:D}
 \begin{aligned}
 U_i&=2\big[S-(x^2-y^2)\cos t_i-2xy\sin t_i\big],\\
 D_*&=w^{10}+L^{40}S^4\prod_{i=1}^6 U_i,&
 T_i&=\frac{2L^{20}}{C_i}\prod_{j\ne i}U_j .
 \end{aligned}
\end{equation}
Since $g_i=U_i/S$ and $\sigma=L^{-20}w^5/S^5$,
\begin{equation}\label{eq:polypulse}
 P_i=\frac{w^5 T_i}{D_*}.
\end{equation}
All $U_i$ are nonnegative, and $D_*$ is homogeneous of degree $20$
and strictly positive for $w>0$. For a trigonometric polynomial $f$
in $p$ of degree at most $K$, write $[f]=w^K f(p)$. This is a homogeneous
polynomial in $u,v$ of degree $2K$ by \eqref{eq:coord}. Define
\begin{equation}\label{eq:clear}
 H=[h],\qquad Q=Z H D_*,\qquad \widehat F_a=Q F^0.
\end{equation}

\begin{lemma}\label{lem:degree}
The factor $Q$ has degree $142$ and is positive for $w>0$.
The field $\widehat F_a$ extends to a homogeneous polynomial field of
degree $143$, with coefficients affine in $a$ over $\Q$.
It vanishes on $w=0$, and on $S=0$, $w>0$ it is $-L^{500}QY$.
\end{lemma}
\begin{proof}
We have $2+2K+20=142$ and $h>0$ by Lemma~\ref{lem:grid}.
For the other assertions, put $s_p=2uv$, $c_p=2v^2$, so that
$\sin p=s_p/w$ and $1-\cos p=c_p/w$. Substitution gives
\begin{equation}\label{eq:numerators}
 \begin{aligned}
 H D_* V_p
   &= S w^4\big(H T_2+q[A]T_4\big)-S w^3 H T_6 s_p,\\
 H D_* V_n
   &= w^3 T_6 s_p\big(S[h']+w[k']\big),\\
 Q b&=Z w^5 T_5[R]\\
 &\quad -L^{500}\big(w H D_*+
       Z S^3 w (H T_1 c_p+ w q[E_0] T_3)\big).
 \end{aligned}
\end{equation}
Thus every denominator in \eqref{eq:world} cancels, including $Z$
in the scale terms. Each summand uses at most one of $q,H,[h'],[k']$
and all remaining coefficients are rational and independent of $a$.
Since $F^0$ scales linearly under positive dilations, $QF^0$ is
homogeneous of degree $143$.

On $w=0$ the three expressions in \eqref{eq:numerators} and $Q$
all vanish. On $S=0$ all $U_i$ and $T_i$ vanish. The only nonzero
contribution to the field there is the radial term $-L^{500}QY$.
\end{proof}

\subsection{Convergence and the stability decision}\label{sec:decision}

For $a\in\N$ the two coordinate planes are invariant, as is
$\Omega$ by uniqueness. On the sphere in $\Omega$, the angular
velocity and the radial rate for $\widehat F_a$ are $Q(F^0-bY)$
and $Qb$. On any compact segment $\dd t=Q\,\dd s$ is a change from
angular time $s$ to clock time $t$ with positive bounded speed and
reciprocal speed. Conversely, \eqref{eq:inverse} gives such a change
on every compact clock segment, since the scale stays positive
and finite. In either direction,
\begin{equation}\label{eq:correspond}
 \int Qb\,\dd s=\int b\,\dd t .
\end{equation}
In particular there is no restriction on the initial state in
taking $\mathcal S(q)$.

Fix a spherical initial point in $\Omega$. Choose real lifts of
$t,p$ so that \eqref{eq:inverse} gives this point at the initial
time. This is possible since adding $2\pi$ to either angle reverses
the sign of its coordinate pair. We continue these lifts along the
solution of \eqref{eq:ode}. By Lemma~\ref{lem:uniform} that solution
exists on every finite forward clock interval. On each such interval
\eqref{eq:inverse} and $\dd s=\dd t/Q$ give a finite angular segment
from the same initial point. Uniqueness identifies it with a segment
of the angular solution, which exists for all $s\ge0$ by compactness.
Thus the increasing clock reaches every finite forward time and
tends to infinity with $s$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose a single positive integer clearing the rational coefficients
of the constant and linear parts of $\widehat F_a$. Multiplying
by it gives $F_a=G+aH_0$ with integer coefficients. For higher
odd degrees multiply also by $Z^{(D-143)/2}$. These operations
leave the spherical orbits and their accumulated gains unchanged
up to a constant rescaling of angular time.

\textbf{(1)} On $w=0$ every point is stationary. On $S=0$ with
$w>0$ the angular direction is fixed and its radial rate is
strictly negative. In $\Omega$ the gain tends to $-\infty$
by \eqref{eq:correspond} and Proposition~\ref{prop:turn}(1).
Thus every initial direction has a finite upper bound on gain,
and off $w=0$ the radius tends to zero. By Lemma~\ref{lem:polar}
every trajectory is bounded and forward complete, so these conclusions
hold in the original time.

\textbf{(2)} The two coordinate planes give no positive gain.
By Lemma~\ref{lem:polar} and \eqref{eq:correspond} stability is
equivalent to $\mathcal S(q)<\infty$. Given $\mathfrak m$,
compute $e(\mathfrak m)$ by Lemma~\ref{lem:fin} and then $a$ by
\eqref{eq:solve}. Proposition~\ref{prop:turn}(2) and Lemma~\ref{lem:table}(2) give
\[
 \mathfrak m\in\Fin
 \quad\Longleftrightarrow\quad 0\text{ is stable for }G+aH_0 .
\]
The choices in \eqref{eq:targets} are computable with strict
tolerances. All subsequent operations on coefficients are rational
and finite, including dense expansion if required. This gives
many-one reductions from $\Fin$ to the parameter set and then to
$\LS(4,D)$. Proposition~\ref{prop:upper} gives the upper bound
for both sets.
\end{proof}

Positive rescaling places the reduction on a bounded segment in coefficient space.

\begin{cor}\label{cor:line}
Both endpoints of $(1-\theta)H_0+\theta G$ are stable.
On the sequence $\theta=1/(1+a)$, $a\in\N$, the convergence
assertion of Theorem~\ref{thm:main}(1) holds and the stability
problem is $\sig$-complete. Both answers occur arbitrarily close
to $\theta=0$ on the sequence.
\end{cor}
\begin{proof}
For $a=0$ we have $z=41\,581$ and $E=0$. At a second mark $I=0$
by definition and $T=0$ by \eqref{eq:bit}. After this restart the
code consists only of $\mathsf P$ instructions. Thus $\mathcal M(0)\le2$,
so $G$ is stable by \eqref{eq:comparison}.

For $H_0$, the first term in $Qb$ in \eqref{eq:numerators} is
independent of $a$. The expression multiplied by $-L^{500}$ is
affine and nonnegative for all $a\in\N$, so its coefficient of $a$
is nonnegative. Thus the radial rate for $H_0$ is everywhere
nonpositive. At $\theta=1/(1+a)$ the field is $F_a/(1+a)$,
which changes only the speed. Both answers must occur infinitely
often because every finite or cofinite subset of $\N$ is decidable.
\end{proof}

For $a=13$ we give explicit initial directions that show instability
through arbitrarily large amplification. We have $q=473\,551$ and
$z=236\,776=2^3\cdot29\,597$. Thus $E=3$, whose low-to-high bits
begin $110$. The first instruction returns immediately. At the label
$\mathsf{op}_2$ with $(C,I,T,Y,X)=(0,0,0,0,1)$, one return takes
$16$ steps. The exits from the mark, fetch and skip take three steps,
the bit readings of $3,1,0$ take respectively six, three and two,
and two address decrements bring us back to the mark. The net
multiplier is $z/(8q B^{16})$, since the only change of exponents
to undo in the course of this return is the load of three units into
$C$. Starting at $m=11(Bq)^{16l}$ permits $l$ such returns.

For an explicit sequence of unit initial vectors put $\kappa=1+44ML^{600}q$.
For $l\ge1$ take
\[
 \xi_l=\frac{11\kappa(Bq)^{16l}}3-\frac{83}{48},\qquad
 \omega_l=\frac{(\sqrt{\xi_l}\cos(1/8),-\sqrt{\xi_l}\sin(1/8),1,0)}
                 {\sqrt{1+\xi_l}} .
\]
Here $d_{\mathsf{op}_2}=-83/48$, so \eqref{eq:coord} gives the
starting data of Lemma~\ref{lem:padding} for the $16l$ steps.
Exactly $l$ marks precede the final vertex. By \eqref{eq:limit}
and \eqref{eq:correspond}, the trajectory from $\omega_l$ reaches
a norm greater than $\exp((2\pi l-1)/q)$ in finite time.
Thus $G+13H_0$ is unstable although every trajectory off the
stationary plane tends to zero.

For a stable field in the family, denote its maximal amplification
by
\[
 \mathcal A(a)=
 \sup_{Y(0)\ne0,\ t\ge0}\frac{|Y(t)|}{|Y(0)|}.
\]
The lower bound in \eqref{eq:comparison} gives an obstruction even
when only stable inputs are supplied.

\begin{cor}\label{cor:bound}
No algorithm, given $a$ and promised that $F_a$ is stable at the origin,
always terminates with an integer upper bound on $\mathcal A(a)$.
Nor can one always compute a positive rational stability radius
$\delta$ for $\eps=1$ on these inputs.
\end{cor}
\begin{proof}
Given a Turing machine on the blank tape, construct a second machine
$\mathfrak m$ which simulates it. If it halts after $s$ steps,
$\mathfrak m$ then emits $s+1$ signals and halts. Otherwise $\mathfrak m$
emits none. Thus $N_{\mathfrak m}$ is finite in either case, and
the parameter $a$ in the reduction always gives a stable field.
By Lemma~\ref{lem:polar}, \eqref{eq:correspond}, \eqref{eq:comparison}
and Lemma~\ref{lem:table},
\[
 \log\mathcal A(a)=\mathcal S(q)\ge
 \frac{2\pi}{q}(1+N_{\mathfrak m}).
\]
If the algorithm returned $J\ge\mathcal A(a)$, any halt would have
to occur within $qJ$ steps since $\log J\le J$. This would decide
the halting problem. A stability radius $\delta$ would likewise
give the integer bound $\lceil2/\delta\rceil$ by \eqref{eq:polar}.
\end{proof}

For every fixed $N>4$ and odd $D\ge143$, the set $\LS(N,D)$ of
rational coefficient lists is also $\sig$-complete. Indeed, adjoining
$N-4$ coordinates with zero velocities preserves stability in both
directions. The extra coordinates stay constant, and setting them to
zero recovers the original system. Thus the extended family has exactly
the stable parameter set of Theorem~\ref{thm:main}(2), and each of
its trajectories is bounded on $[0,\infty)$. Proposition~\ref{prop:upper}
gives the upper bound for $\LS(N,D)$.

\section{Amplification in individual directions}\label{sec:amplification}

The large transients of Section~\ref{sec:realization} occur near
the plane of equilibria. We now bound their contribution to moments
of the maximal amplification.

Fix the degree and the integer fields of Theorem~\ref{thm:main}. On
the unit sphere, with normalized area measure $\mu$, put
\[
 A_a(\omega)=\sup_{t\ge0}|Y(t)|\qquad
 (Y(0)=\omega,\ \dot Y=F_a(Y)).
\]
Thus $A_a\ge1$ is finite everywhere. It is lower semicontinuous as a
supremum of continuous functions of the initial condition. Its
supremum is therefore its essential supremum, since every nonempty
open set has positive area. By Lemma~\ref{lem:polar}, stability is
equivalent to $A_a\in L^\infty(\mu)$.

We first give a finite time horizon away from the equilibrium plane.
In the notation of Section~\ref{sec:realization}, $w=u^2+v^2$
on the sphere, so $1+n=1/w$ in $\Omega$. In computability statements
about functions on the sphere, an initial direction is given by
rational approximations to any requested accuracy.

\begin{lemma}\label{lem:horizon}
Given rational $0<\eta\le1$, one can compute an integer $T$ such
that for all $a\in\N$ and all $\omega$ with $w\ge\eta$,
\[
 A_a(\omega)=\exp\left(\max_{0\le s\le T}g(s,\omega)\right)
\]
in the angular time of $F_a$. This function is uniformly computable
on the indicated set from $a,\eta$.
\end{lemma}
\begin{proof}
At $S=0$ the maximum gain is zero. Otherwise the initial partial
turn, if present, leaves $1+n\le L^3/\eta$ by Lemma~\ref{lem:uniform}.
As in the proof of Proposition~\ref{prop:turn}(1), the initial run of
full good turns, if nonempty, starts with $m\le11(L^3/\eta+2)$.
It therefore has at most $1+m\le L^4/\eta$ marks. A segment starting
at $\omega$ and containing $d$ complete bad turns has gain at most
$U(2+L^4/\eta-d)$. Once $d$ reaches $b_*=\lceil3+L^4/\eta\rceil$,
the gain measured from $\omega$ remains negative.

Until $b_*$ bad turns have ended, a bound for $1+n$ is
$V_*=\lceil L^{3(b_*+2)}/\eta\rceil$. Indeed at the ends of good
turns the scale decreases, and each other turn or part thereof
increases $1+n$ by at most a factor $L^3$, with one further such
factor sufficient within a good turn. A run of $r>0$ good turns
requires $2^{r-1}\le V_*$ by \eqref{eq:track} and the lower
threshold on $\xi$. Thus $r\le V_*$. The elapsed clock time is at most
$7(1+b_*(1+V_*))$. On the unit sphere the clock speed in angular
time is at least
\[
 Q\ge (q/L) w^{K+10}\ge 1/(L V_*^{70}),
\]
since the integer clearing factor is at least one. Hence we can
take $T=7L V_*^{70}(1+b_*(1+V_*))$.
The finite-time approximation in Proposition~\ref{prop:upper}
applies uniformly, including its modulus of dependence on initial
conditions. Exponentiation on the resulting computably bounded range
is effective.
\end{proof}

For the next assertion a real number is computable uniformly in given
integers if an algorithm on those inputs and $k\in\N$ returns a
rational within $2^{-k}$ of the number.

\begin{theorem}\label{thm:moments}
There is a computable strictly increasing sequence of positive integers
$a^{(j)}$, $j\ge1$, with the following properties.
\begin{enumerate}
\item The set of $j$ such that $A_{a^{(j)}}\in L^\infty(\mu)$ is
$\sig$-complete.
\item For every $j$ and $w>0$,
\begin{equation}\label{eq:envelope}
 1\le A_{a^{(j)}}(\omega)\le(2-\log w)^{1/j}.
\end{equation}
For each integer $p\ge1$ the moments $\int A_{a^{(j)}}^p\,\dd\mu$
are computable uniformly in $j,p$. In particular $A_{a^{(j)}}\to1$
in every $L^p(\mu)$ with $1\le p<\infty$.
\end{enumerate}
\end{theorem}
\begin{proof}
\textbf{(1)} Enumerate Turing machines with signals by their finite
descriptions, with an effective index for each description. For machine
$j$ solve \eqref{eq:solve} as in Theorem~\ref{thm:main}, now choosing
$a^{(j)}$ greater than all previous choices and large enough that
$q\ge jL^{65}$. This is possible along the arithmetic progression
of solutions. Membership is equivalent to finitely many signals from
machine $j$, proving completeness.

\textbf{(2)} Suppose the initial run of full good turns has $r\ge3$
marks. At the last one, the stored counter $X$ satisfies
$\val_3(X)\ge r-2$ with $X>0$, by Lemma~\ref{lem:fin} applied
after the second mark. The integer storing this $X$ is at least
$11^X\ge11^{3^{r-2}}$. Since every multiplier in
\eqref{eq:cmult} is less than one, the first integer in the run is
at least this large. On the other hand it is at most $L^4/w$,
by the estimate for the initial run in Lemma~\ref{lem:horizon}
with the actual starting scale. Thus
\[
 r\le2+\log_3(4\log L-\log w),
\]
which also holds for $r\le2$. Allowing the two partial turns and
using the nonpositive contribution of all subsequent groups gives
\[
 \log A_{a^{(j)}}(\omega)
 \le \frac{L^{64}}q\big(4+\log_3(4\log L-\log w)\big)
 \le\frac1j\log(2-\log w).
\]
For the last inequality use $4\log L+x\le4L(2+x)$ for $x\ge0$
and $4+\log(4L)\le (L-1)\log 2$. At $S=0$ the same conclusion
holds since $A_{a^{(j)}}=1$. This proves \eqref{eq:envelope}.

Under $\mu$ the variable $w$ is uniform on $[0,1]$. Indeed, writing
the two planes as complex lines, we parametrize the sphere by
\[
 (w,\theta,\phi)\longmapsto
 (\sqrt{1-w}\,\ee^{\ii\theta},\sqrt w\,\ee^{\ii\phi}).
\]
The coordinate vectors are orthogonal, with squared lengths
$1/(4w(1-w)),1-w,w$ for $0<w<1$.
Hence the area element is $\frac12\,\dd w\,\dd\theta\,\dd\phi$.
For integer $p\ge1$ and $\eta=2^{-m}$, integration by parts gives
\[
 \int_{w<\eta} A_{a^{(j)}}^p\,\dd\mu
 \le\int_0^\eta(2-\log w)^p\,\dd w
 \le 2^{-m}\sum_{k=0}^p\frac{p!}{(p-k)!}(2+m)^{p-k}.
\]
This bound tends effectively to zero. On $w\ge\eta$ the integrand is
uniformly computable by Lemma~\ref{lem:horizon}. Its modulus in these
coordinates is computable even at $w=1$ since $|\sqrt x-\sqrt y|\le
\sqrt{|x-y|}$ for $x,y\ge0$. Thus mesh sums give the remaining integral
to any requested accuracy. Finally, by concavity,
$0\le A_{a^{(j)}}-1\le (1-\log w)/j$ for $w>0$. The numerator has
finite moments of every order, proving the asserted convergence.
\end{proof}

\appendix
\section{Compilation into two transfer instructions}\label{sec:interpreter}

We prove Lemma~\ref{lem:fin}. The use of just two transfer instructions
keeps the number of tests in the control table small. In particular
we need no separate instruction for incrementing a counter.

\begin{proof}[Proof of Lemma~\ref{lem:fin}]
We first describe the computation using a finite number of registers
depending on the machine. We then implement each register instruction
with $\mathsf P$ and $\mathsf Q$.

\textbf{Step 1. Waiting for a specified signal.}
Use nonnegative integer registers with increments and conditional
unit decrements, testing for zero. Start with $k$ in the first
register and all other registers zero. Increase the first register
to $k+1$ and copy its value into a second register, using a temporary
register to restore the original. Simulate $\mathfrak m$ from the blank
tape. At each signal decrement the second register and return when it
reaches zero. To test for zero, attempt a further decrement and
restore the unit on success. If $\mathfrak m$ halts earlier, enter
a silent loop. The first register still contains $k+1$ on return.

For completeness, keep the current tape symbol in the finite control
and use two registers as stacks for the portions to its left and right.
Choose a base larger than all the positive digit codes of symbols, with
the top digit least significant. To move, push the symbol just written
onto one stack and pop the other. A push multiplies by the base and
adds the digit. A pop replaces the register by its quotient by the
base and gives the remainder to the finite control. An empty stack
returns a blank. Unit transfers into a temporary register, and back,
implement these operations by adding a fixed number per unit or
one unit per complete group. All the branching is finite.

\textbf{Step 2. Arithmetic by transfers.}
At input use $\mathsf Q$ until $Y=0$, giving $X=m=X_{\rm in}+2Y_{\rm in}$.
A failed first $\mathsf P$ now gives the silent loop. On success
continue $\mathsf P$ until $X=0$ and use $\mathsf Q$ back to $Y=0$,
so that $X=2m>0$. Throughout this step we write sequences of executed
transfers. In the code each transfer is followed by two jumps, one for
failure and one for success, as in Section~\ref{sec:signals}.

Store the registers as exponents of distinct odd primes in $X$, with
the first at $3$. Each arithmetic operation begins and ends with
$Y=0$. Prime factors outside the list have no effect. For any fixed
$r\ge1$ a transfer of one unit of $X$ to $r$ units of $Y$ is possible
by the sequence
\begin{equation}\label{eq:trans}
 \mathsf P\,(\mathsf Q\mathsf P\mathsf P)^{r-1}.
\end{equation}
After a successful first transfer each triple is enabled. It leaves
$X$ unchanged and adds one to $Y$. Thus a sweep of $X$ with
\eqref{eq:trans} followed by $\mathsf Q$ back to $Y=0$ multiplies
$X$ by $2r$. Taking $r=p$ increments the register for $p$.

To test this register at $X=v>0$, transfer each unit by $\mathsf P$,
counting modulo $p$ in the finite control, and transfer back by
$\mathsf Q$. If $v\bmod p\ne0$, report zero with $X=2v$.
Otherwise $p\mid2v$. Fix a power of two $d\ge p$. Transfer each
group of $p$ units of $X$ into $d$ units of $Y$ by using $r=1$
on the first $p-1$ units and $r=d-p+1$ on the last in
\eqref{eq:trans}. There is no incomplete group. After the return
transfer by $\mathsf Q$,
\[
 X=4dv/p,\qquad Y=0.
\]
This decreases precisely the indicated odd-prime exponent by one.

Initially we clear every used exponent other than at $3$ by repeated
tests. Thus the input register for Step~1 equals $\val_3(m)$,
regardless of all other factors in $m$. On return $X>0$, $Y=0$ and
$\val_3(X)=\val_3(m)+1$. Finally, number the finitely many instruction
blocks, replace all destination labels by their numbers and concatenate
the unary blocks in low-to-high order. This gives the required code.
\end{proof}

\section*{Declaration of AI use and author responsibility}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\clearpage
\makeatletter
\hypersetup{pageanchor=false}
\setcounter{page}{1}
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{equation}{0}
\setcounter{footnote}{0}
\@removefromreset{equation}{section}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\theHsection}{supplement.\arabic{section}}
\renewcommand{\theHequation}{supplement.\arabic{equation}}
\hypersetup{bookmarkstype=toc,linkcolor=blue}
\def\@title{Exact data for the degree-$143$ vector fields}
\def\@author{Haibo Lu\\ \small Shanghai Institute of Technology}
\def\@date{December 2026}
\supplementmaketitle
\thispagestyle{plain}
\makeatother

This supplement to \emph{Lyapunov stability is undecidable for homogeneous
polynomial vector fields in dimension four} fixes the rational half-angle coordinates
and the integer normalization for one instance of Theorem~1.1. We use
the notation of Sections~3--6 of the paper. The construction there
allows any choices within the specified tolerances. The calculations
below give an exact expression for every coefficient of a particular
pair $G,H_0$ and explain how to evaluate it without storing a dense
list of large integers.

\section{From a machine to an integer parameter}

For a binary tape with blank zero, we use base three for the stacks
in Appendix~A, with digits $1,2$ for the symbols $0,1$. In the
two-counter simulation the virtual registers for the requested signal
index, the number of signals still needed, the left and right stacks
and temporary storage use the primes $3,5,7,11,13$ in that order.
These primes encode exponents in the \emph{value of the counter $X$}.
The interpreter separately stores $X$ itself as $\nu_{11}(m)$.
In particular using $13$ inside $X$ does not modify the test
$\nu_{13}(m)$ for the length of the physical computation.

The code $e$ has unary blocks, low bit first. To solve the congruence
for $a$ in (3.3) of the paper, use the least positive odd $d$ such that
\[
 d\,2^e\equiv 41\,581\pmod {15\,015},\qquad d\,2^e\ge 41\,581.
\]
Indeed the congruence has one class modulo $15\,015$, and adding
$15\,015$ changes parity. Taking increments of $30\,030$ then
preserves both conditions on the residue and parity. Now
\begin{equation}\label{eq:argument}
 a=\frac{d\,2^e-41\,581}{15\,015},\qquad
 z=d\,2^e,\qquad q=2z-1 .
\end{equation}
This agrees with the least nonnegative solution modulo $2^{e+1}$,
since the next possible $d$ adds $2^{e+1}$ to $a$.
The bit length of $e$ can be moderate while the ordinary binary
expansion of $a$ is impractically long. The pair $(d,e)$ specifies
it exactly. To recover $a\bmod b$ for any positive integer $b$,
reduce $d\,2^e-41\,581$ to $[0,15\,015b)$ modulo $15\,015b$ and
divide by $15\,015$. This works whether or not $b$ is coprime to
$15\,015$.

Consider three machines with just one defined transition. On a blank
in state zero each writes a blank and moves right. The first two
halt, emitting zero and one signal respectively. The last emits a
signal and returns to state zero. All start in state zero on a blank
tape. Unspecified transitions halt silently.

\paragraph{Ordered programs.}
We specify the layout because permuting instructions can change $e$
even if all jumps are redirected. In the table, $P(i,j)$ and $Q(i,j)$
are the transfers of Section~3.1 of the paper, with failure row $i$
and success row $j$. The instruction $I_p(i)$ increments the register
at prime $p$ and goes to row $i$. The test $C_p(i,j)$ goes to $i$ if
that register is zero and otherwise decrements it and goes to $j$.
Write $J(i)$ for a jump to row $i$ and $R$ for a return.
Row $11$ loops silently.

Use $h=13,16,31$ for the three machines in order. In each applicable
line the instructions occupy consecutive rows starting at the indicated
number. Execution starts at row zero.
\begin{center}
\begin{tabular}{lll}
\toprule
signals & first row & instructions\\
\midrule
all & $0$ & $Q(1,0), P(11,2), P(3,2), Q(h,3)$\\
all & $4$ & $I_3(5), C_3(8,6), I_5(7), I_{13}(5)$\\
all & $8$ & $C_{13}(12,9), I_3(8), R, J(11)$\\
\midrule
none & $12$ & $J(11)$\\
one or more & $12$ & $C_5(11,13), C_5(10,14), I_5(15)$\\
one & $15$ & $J(11)$\\
infinitely many & $15$ & $C_7(19,16), I_{13}(17), I_{13}(18), I_{13}(15)$\\
infinitely many & $19$ & $C_{13}(21,20), I_7(19), I_7(22)$\\
infinitely many & $22$ & $C_{11}(26,23), C_{11}(26,24), C_{11}(28,25)$\\
infinitely many & $25$ & $I_{13}(22), C_{13}(12,27), I_{11}(26)$\\
infinitely many & $28$ & $C_{13}(30,29), I_{11}(28), J(11)$\\
\midrule
all & $h$ & $C_5(h+1,h), C_7(h+2,h+1)$\\
all & $h+2$ & $C_{11}(h+3,h+2), C_{13}(4,h+3)$\\
\bottomrule
\end{tabular}
\end{center}
Rows $0$--$3$ double the positive input $X+2Y$ and send a zero input
to row $11$. The four rows starting at $h$ clear all registers except
the one at $3$ before row $4$ increments the target index. Rows $4$--$9$ prepare the countdown of Appendix~A.
For a signal, rows $12$--$14$ decrement this countdown and test
whether to return. In the continuing machine rows $15$--$21$ push
the digit $1$ on the left stack. Rows $22$--$29$ pop the right stack,
sending a blank to row $12$ and the other symbol to row $30$.

\paragraph{From rows to blocks.}
We expand the rows in numerical order, starting at block zero.
The address of a row, sweep or stage is its first block.
Every transfer occupies three blocks. If its failure and success targets
start at blocks $i,j$, the block values are respectively
$(0,3+i,3+j)$ for $\mathsf P$ and $(1,3+i,3+j)$ for $\mathsf Q$.
A jump to block $i$ has value $3+i$ and a return has value $2$.

For integers $1\le b\le c$ a sweep consists of $b$ stages in order
$k=0,\ldots,b-1$, with specified exits $e_k$. Each stage consists
of a forward string followed immediately by one more $\mathsf Q$
for the transfer back. The string is $\mathsf P$ except at the last
stage, where it is $\mathsf P(\mathsf Q\mathsf P\mathsf P)^{c-b}$.
Success in the string advances within it or, at its end, goes to the
first transfer of stage $(k+1)\bmod b$. Failure of the initial
$\mathsf P$ goes to the extra $\mathsf Q$ of this stage. All other
failures in the string go to row $11$. The extra $\mathsf Q$ loops
on success and takes exit $e_k$ on failure. Thus the sweep occupies
$6b+9(c-b)$ blocks.

For $I_p(i)$ use $(b,c)=(1,p)$ with exit $i$. For $C_p(i,j)$
concatenate the sweeps $(p,p)$ and $(p,2^{\lceil\log_2 p\rceil})$.
In the first, $e_0$ starts the second sweep and $e_k$ goes to row $i$
for $k>0$. In the second, $e_0$ goes to row $j$ and $e_k$ to row $11$
for $k>0$. This specifies even the unreachable branches.

The starting block of each row is now the sum of the preceding
lengths. For example rows $10,11,12$ start at blocks $444,445,446$.
The first six block values are $(1,6,3,0,448,9)$ in all three
programs. Encoding each value $b$ by $1^b0$ from low to high bits
gives the following results in \eqref{eq:argument}.
\begin{center}
\begin{tabular}{lrrrc}
\toprule
signals & blocks & bits of $e$ & $d$ & origin\\
\midrule
none & 987 & $321\,607$ & $17\,333$ & stable\\
one & $1\,203$ & $457\,185$ & 233 & stable\\
infinitely many & $3\,144$ & $2\,673\,063$ & $9\,143$ & unstable\\
\bottomrule
\end{tabular}
\end{center}
As a short arithmetic check, the residues of $e$ modulo $60$ are
$57,29,9$, respectively, and $2^{60}\equiv1\bmod 15\,015$.
The stability conclusions follow from the reduction in Theorem~1.1.
The smaller unstable example $a=13$ in Section~6.3 uses an immediate
return.

\section{Rational half-angle coordinates for the phase nodes}

The ideal angles $r_j$ and $r_j+2\pi/2640$ in (4.2) and (4.6) of the
paper are rational fractions $f$ of a turn, with $0<f<1$. We choose
nearby angles $a_j,\beta_j$ with rational half-angle sines and cosines.
Put $t=\min(f,1-f)$ and $x=\pi t/2$. We approximate $\tan x$ and
reflect the half-angle cosine when $f>1/2$. Angle errors are measured
in radians.

With $P=2^{96}$ and $D_{\rm fp}=2^{16}$ we use
\[
 b=\lfloor P\pi\rfloor=248902613312231085230521944622,
 \qquad x_0=\lfloor tb/2\rfloor .
\]
For an integer-only check on $b$, use
$\pi=16\arctan(1/5)-4\arctan(1/239)$, which follows by the tangent
addition formula. For each arctangent take the first $32$ terms of
the alternating series and bound the positive remainder by the
next term. Both endpoints of the resulting interval for $P\pi$
have floor $b$.

Starting with $b_0=P$, form the integer terms
\[
 b_j=\left\lfloor \frac{b_{j-1}x_0}{jP}\right\rfloor
 \quad(1\le j\le25),\qquad
 c+\ii s=\sum_{j=0}^{25}\ii^j b_j,\qquad
 v_0=\lfloor D_{\rm fp}s/c\rfloor .
\]
The error of $x_0/P$ as an approximation to $x$ is less than $2/P$.
Since $x_0/P<1$, the integer recursion contributes at most $j/P$
to the error in each normalized term of order $j$. The error in
each of $c/P$ and $s/P$ relative to $\cos x$ and $\sin x$ is at most
\[
 (2+325)/P+1/26!<2^{-80}.
\]
Here both trigonometric functions are $1$-Lipschitz. Since $\cos x$
and $c/P$ exceed $1/2$, $|s/c-\tan x|<2^{-76}$.
By the derivative bound on $4\arctan$, the angle error is below
$4(2^{-16}+2^{-76})<1/8000$ as required.

Let $\sigma_f=1$ for $f\le1/2$ and $\sigma_f=-1$ otherwise.
For the chosen angle $\gamma$ define
\begin{equation}\label{eq:triple}
 (C_\gamma,S_\gamma,D_\gamma)
 =\frac1g\big(\sigma_f(D_{\rm fp}^2-v_0^2),\,
          2D_{\rm fp}v_0,\,D_{\rm fp}^2+v_0^2\big),
\end{equation}
where $g$ is the positive gcd of the three entries before division.
The two half-angle coordinates are $C_\gamma/D_\gamma$ and
$S_\gamma/D_\gamma$. For the reset node zero use $(1,0,1)$.

\section{One positive integer clearing factor}

We clear the angular and clock denominators separately so that the
same positive multiplier works for every parameter.
For a rational number $c$, write $\num(c),\den(c)$ for its reduced
numerator and positive denominator. As in the paper $K=60$,
$w=u^2+v^2$ and $[f]=w^K f(p)$. The forms
$J_\gamma=C_\gamma v-S_\gamma u$ use the triples in
\eqref{eq:triple}. For $\mathcal V=\{0\}\cup\{a_j\}$ put
\[
 \Delta_\gamma=\prod_{\theta\in\mathcal V\setminus\{\gamma\}}
    (C_\theta S_\gamma-S_\theta C_\gamma),\qquad
 b_\gamma=\frac{D_\gamma^{2K}}{\Delta_\gamma^2}.
\]
By cancellation in the cardinal products,
\begin{align*}
 [l_\gamma]&=b_\gamma\prod_{\theta\in\mathcal V\setminus\{\gamma\}}J_\theta^2,\\
 [A]&=b_A\prod_j J_{a_j}J_{\beta_j},\qquad
 b_A=\frac{2^{2K}}{\prod_j D_{a_j}D_{\beta_j}},\\
 [E_0]&=\prod_{\ell}\left(w^{N_\ell}
   -\epsilon_\ell\,\Im\big((u+\ii v)^{2N_\ell}\big)\right).
\end{align*}
The last factor has a plus sign for $\ell=11$.
Let $W$ be the least common multiple of $\den(b_A)$ and
the denominators of the coefficients in $a$ of
\[
 b_\gamma h(\gamma),\quad b_\gamma k(\gamma),\quad b_\gamma R(\gamma)
 \qquad(\gamma\in\mathcal V).
\]
Then $W$ clears each required angular polynomial. This includes
$[h']$ and $[k']$, since differentiation at fixed $w$ acts by
$(u\partial_v-v\partial_u)/2$ and sends $J_\theta^2$ to
$J_\theta(C_\theta u+S_\theta v)$.

For the clock, the constants $C_i$ indexed by window in (4.11)
of the paper equal $4608/625$ at centers $1,4$ and
$64512/15625$ at the other four. Each $25U_i$ is an integer form.
Consequently the integer
\[
 W_t=25^6\prod_{i=1}^6\num(C_i)
\]
clears $D_*$ and all $T_i$ in (6.4) of the paper. Every term of the lifted
field contains one angular and one clock factor, allowing factors
that equal one. The two half-speeds are cleared by a further factor
of two. At degree $143$ we therefore take
\[
 F_a=2 W W_t\widehat F_a,\qquad G=F_0,\qquad H_0=F_1-F_0 .
\]
The positive integer $2 W W_t$ has $97\,334$ binary digits. For every
larger odd $D$ use the additional factor $Z^{(D-143)/2}$ in the paper.
For example, restriction to $x=y=v=0$ gives the pure coefficient
\begin{equation}\label{eq:pure}
 [u^{143}](F_a)_3=-2 W W_t L^{500}q .
\end{equation}

\section{Coefficient extraction and finite checks}

We extract a single coefficient by fixing the degrees in $(x,y)$ and
$(u,v)$ separately. In (6.4)--(6.7) of the paper, split $D_*$ into its
$w^{10}$ term and its term of degree $20$ in $(x,y)$. The remaining
clock polynomials depend only on $(x,y)$ and the angular polynomials
only on $(u,v)$. In a term with $Z^r$, the desired degree in $(x,y)$
fixes the number of factors $S$ selected in $(S+w)^r$ and hence their
binomial coefficient. The remaining power of $w$ follows by total
degree. Setting $y=v=1$ within these degrees reduces the computation
to two univariate coefficient extractions.

\paragraph{All positions modulo a prime.}
For $D=143+2s$ the degree in $(x,y)$ is at most $23+2s$ by (6.7)
and the factor $Z^s$. Use radices $b_u=D+1$, $b_x=24+2s$. Both
calculations use the angular and clock forms of Section~3. We compared
the preceding extraction modulo $p_*=2^{61}-1$ with direct substitution
in the polynomial expressions for $F_a$ over $\mathbb F_{p_*}[T]$
at
\[
 (x,y,u,v)=(T^{b_u},T^{b_u b_x},T,1).
\]
Indeed $x^iy^ju^kv^{D-i-j-k}$ gives exponent $b_u(i+b_x j)+k$,
from which $k,i,j$ are recovered successively since $k<b_u$ and
$i<b_x$. For each input we checked all four components, including
zeros, in the $4\sum_{r=0}^{b_x-1}(r+1)(D+1-r)$ positions with
$i+j<b_x$. The two calculations agreed throughout.
\begin{center}
\begin{tabular}{ccccr}
\toprule
$D$ & $a$ & $b_u$ & $b_x$ & positions per input\\
\midrule
143 & $0,1,13$ & 144 & 24 & $154\,400$\\
145 & $4$ & 146 & 26 & $181\,584$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Selected coefficients over the integers.}
At degree $143$ and each $a=0,1,13$ we also compared the extraction
with direct recursion through the four-variable polynomial expressions.
At a product $UV$ this recursion uses
\[
 [Y^\alpha](UV)=\sum_{0\le\beta\le\alpha}
       [Y^\beta]U\,[Y^{\alpha-\beta}]V,\qquad Y=(x,y,u,v).
\]
All nine integer comparisons agreed. At these positions we also
verified $F_{13}=F_0+13(F_1-F_0)$ over $\Z$. The table gives the
component, the exponent vector $\alpha$ and the corresponding residues
for $G$ and $H_0$ modulo $p_*$.
\begin{center}
\begin{tabular}{ccrr}
\toprule
component & $\alpha$ & $G$ & $H_0$\\
\midrule
3 & $(0,0,143,0)$ & $409\,597\,896\,983\,244\,461$ & $890\,449\,857\,903\,940\,010$\\
1 & $(5,12,48,78)$ & $1\,994\,651\,960\,142\,023\,565$ & $880\,353\,426\,547\,579\,246$\\
4 & $(3,15,51,74)$ & $386\,002\,363\,151\,795\,723$ & $348\,453\,088\,045\,113\,430$\\
\bottomrule
\end{tabular}
\end{center}
The first row follows from \eqref{eq:pure}. For the other two, only
the term containing $ZS^3w$ in (6.7) of the paper contributes at
the required degrees $17,18$ in $(x,y)$. The factor $Z=S+w$ contributes
$w$ in the first component and $S$ in the fourth at these degrees.
With $y=v=1$, put $\mathcal B=2HT_1+wq[E_0]T_3$. The exact coefficients
of $F_a$ in rows two and three are respectively
\[
 -2WW_t L^{500}[x^4u^{48}](S^3w^2\mathcal B),\qquad
 -2WW_t L^{500}[x^3u^{51}](S^4w\mathcal B).
\]

\section{Verifying the polynomial identities}

We first check the half-angle coordinates used in Section~3 of this
supplement. We then verify the angular and clock polynomials over
the integers and compare the resulting field with (6.2) of the paper.

\paragraph{Half-angle triples.}
We checked the rounding in Section~2 separately at each of the $120$
targets. For an independent enclosure of $\pi$, use the same arctangent
identity with $24,25$ terms at $1/5$ and $8,9$ at $1/239$, reversing
the bounds in the subtracted term. With $\pi_-,\pi_+$ the resulting
endpoints, put
\[
 x_-=\frac{\lfloor 2^{64}\pi_-t/2\rfloor}{2^{64}},\qquad
 x_+=\frac{\lfloor 2^{64}\pi_+t/2\rfloor+1}{2^{64}}.
\]
Let $s_j,c_j$ denote the sums of the first $j$ nonzero Taylor terms
for sine and cosine respectively. On $0<x_-<x_+<1$ the alternating
bounds and monotonicity of the tangent give
\[
 l=\frac{s_8(x_-)}{c_9(x_-)}
 \le \tan(\pi t/2)\le
 r=\frac{s_9(x_+)}{c_8(x_+)} .
\]
Both denominators are positive. For every target the checks gave
\[
 \lfloor D_{\rm fp} l\rfloor=\lfloor D_{\rm fp} r\rfloor=v_0,\qquad
 r-l<10^{-10},\qquad 4(r-v_0/D_{\rm fp})<1/8000 .
\]
Thus both the floor and the angular tolerance were checked. Replacing
$v_0$ in \eqref{eq:triple} by the common floor and reducing by the
gcd gave the same triple in each case. For the $60$ fractions $f>1/2$
we negated the cosine numerator alone. This reflection preserves the
angular error.

\paragraph{Angular and clock forms.}
We compared $W[A], W[E_0], WH, W[h'], W[k'], W[R]$ with the forms
obtained from (4.5), (4.7) and (4.8) of the paper. The parameters
$a=0,1$ suffice by affinity. Homogeneity of degree $120$ in $u,v$
permits setting $v=1$ and comparing all $121$ coefficients in $u$.
To recover a cardinal function, form the product of all $61$ squares
$J_\theta^2$, divide out $J_\gamma^2$ and divide the resulting form
by its value at $(C_\gamma/D_\gamma,S_\gamma/D_\gamma)$. Euler's
identity gives the derivatives. For $P(u)=[f](u,1)$,
\[
 2[f'](u,1)=120uP(u)-(1+u^2)P'(u).
\]
The values of $h,k,R$ in (4.8) use the interpreter rows in Section~3.2
of the paper, including the $D_0,D_1$ exits for both $d$ and $r$.

For $W_t D_*$ and $W_t T_i$ set $y=1$ and keep $w$ as a variable of
weight two. The weighted degrees are at most $20$, so comparison
over $\Z[x]$ at $w=0,\ldots,10$ suffices. We used both (6.4) of the
paper and $U_i=4(x\sin(t_i/2)-y\cos(t_i/2))^2$.

\paragraph{Reassembling the field.}
One can verify the last operations using independent symbols for
the six angular and seven clock forms. At sums the total state degrees
must agree, and at products they add. Upper bounds for the degree
in $a$ combine by maximum and addition, respectively. For each rational
weight $c$ cleared by $W$, one can compute $(W/\den(c))\num(c)$,
checking that the integer division has zero remainder.

We verified $S=x^2+y^2$, $w=u^2+v^2$ and the multiplier $L^{500}$
separately. We then compared the six polynomial expressions obtained
from (6.7) of the paper with
\[
 2WW_t Q\,(F^0_1,F^0_2,F^0_3,F^0_4,b,1),
 \qquad Q=(S+w)H D_* .
\]
On the right we used the rational expressions (4.13), (4.15), (6.2)
and (6.5) with $n=S/w$. The factors $W$ and $W_t$ cancel within the
angular ratios and the pulses, respectively. In each comparison the
numerator of the difference vanished identically. The last two
components give the log-radius rate and the clock speed on the unit
sphere.

These checks concern exact formulas for a particular pair $G,H_0$.
The estimates for all solution segments in the paper establish
convergence and the stability classification.

\section*{Declaration of AI use and author responsibility}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}